\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{thm-restate}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{placeins,booktabs,needspace,array}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz,tcolorbox}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,shapes.geometric}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdfauthor={Nisarg Shah},pdftitle={The Surprising Frontier of Fairness and Efficiency for Mixed Manna},pdfsubject={Introspective and extrospective EF1, fractional Pareto optimality, and the repair framework}}
\usepackage[nameinlink]{cleveref}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\newtheorem{remark}{Remark}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{equation}{Equation}{Equations}
\newtcolorbox[auto counter,crefname={Open Question}{Open Questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}
\newtcolorbox{questionbox}{
  title={Question},
  colback=gray!4!white,colframe=black!70,
  colbacktitle=gray!10!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt
}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\DeclareMathOperator*{\argmax}{arg\,max}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\topk}{top}
\newcommand{\R}{\mathbb R}

\newcommand{\EFone}{\mathrm{EF1}}
\newcommand{\EFmixed}{\mathrm{EF}[1,1]}

\newcommand{\IXEF}{\mathrm{IXEF1}}

\newcommand{\Thg}{\Theta^{\mathrm g}}
\newcommand{\Thc}{\Theta^{\mathrm c}}
\newcommand{\Thp}{\Theta^{+}}
\newcommand{\Thm}{\Theta^{-}}
\newcommand{\rhog}{\rho^{\mathrm g}}
\newcommand{\rhoc}{\rho^{\mathrm c}}
\newcommand{\rhox}{\rho^{\times}}
\newcommand{\rhop}{\rho^{+}}
\newcommand{\rhom}{\rho^{-}}
\newcommand{\vmax}{v_{\max}}
\newcommand{\vmin}{v_{\min}}
\newcommand{\Phimax}{\Phi_{\max}}

\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother
\title{The Surprising Frontier of\\Fairness and Efficiency for Mixed Manna}
\author{Nisarg Shah\\University of Toronto}

\begin{document}
\maketitle

\begin{abstract}
For allocation of mixed manna to agents with additive valuations, \citet{MS26} show that envy-freeness up to one item (EF1) can be incompatible with fractional Pareto optimality (fPO). \citet{BV26} introduce two relaxations, introspective and extrospective envy-freeness up to one item (IEF1 and XEF1), and prove that both are individually compatible with fPO. We prove that IEF1, XEF1, and fPO can always be guaranteed simultaneously. 

This makes the conjunction of IEF1 and XEF1, which we term IXEF1, one of two maximal fairness criteria known to be compatible with fPO for additive mixed manna, the other being envy-freeness up to one good and one chore (EF[1,1]), whose compatibility with fPO was established recently by \citet{CSV26}. Surprisingly, we show that, within a broader framework of all fairness criteria defined using a monotone Boolean combination of four repairs (an addition to or a deletion from the source or the target bundles), these are provably the two maximal criteria compatible with fPO. This establishes that the frontier of fairness and efficiency for additive mixed manna is disconnected. This is in contrast to the frontiers for additive goods and additive chores, which have a unique maximal fairness criterion (EF1) compatible with fPO. 

Finally, we also show that computing an IXEF1 and fPO allocation belongs to PPAD and takes strongly polynomial time for every fixed number of agents.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by various OpenAI models leading up to \mbox{GPT-6.2 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:introduction}

Allocating desirable items together with undesirable tasks allows one resource to compensate for another. A household may divide both possessions and responsibilities; an organization may distribute both opportunities and duties. We study the additive mixed-manna model, in which every item has a positive, negative, or zero value to each agent, and its sign may differ across agents. Every item must be allocated, and we seek allocations that are both fair and efficient.

Indivisibility rules out envy-freeness in general. Envy-freeness up to one item (EF1) requires that each agent's envy toward another agent can be eliminated by deleting one item, either from her own bundle or from the other bundle. Fractional Pareto optimality (fPO) requires that no allocation, even one that divides items, weakly improves every agent's utility and strictly improves some agent's utility. EF1 and fPO are compatible for goods \citep{BKV18} and for chores \citep{MaharaChores}, but they can be incompatible for mixed manna \citep{MS26}.

Two kinds of relaxations of EF1 retain compatibility with fPO. Envy-freeness up to one good and one chore (EF[1,1]) \citep{Shoshan23} permits deleting one item from each of the two bundles simultaneously; its existence together with fPO follows from the work of \citet{CSV26}. \citet{BV26} permit hypothetical additions as well as deletions. Under introspective EF1 (IEF1), each agent can eliminate all her envy by adding one item to her own bundle or deleting one item from it. Under extrospective EF1 (XEF1), each agent's envy toward another agent can be eliminated by adding one item to the other bundle or deleting one item from it. \citet{BV26} prove that IEF1 is compatible with fPO and that XEF1 is compatible with fPO, using two different topological constructions. This leaves open whether a single allocation can satisfy both guarantees, and how either guarantee compares with EF[1,1].

\begin{questionbox}
Can IEF1 and XEF1 be achieved together with fPO? More broadly, which fairness criteria defined by adding or deleting single items are compatible with fPO?
\end{questionbox}

We answer both questions. The answer to the second one is unexpected: there are exactly two incomparable maximal criteria, EF[1,1] and the conjunction of IEF1 and XEF1.

\subsection{Our results}\label{sec:results}

All existence results allow arbitrary real additive values. Computational results use rational values encoded in binary. We write $n$ for the number of agents, $m$ for the number of items, and $L$ for the binary encoding length of the instance.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[>=Stealth,
  bundle/.style={draw,rounded corners=6pt,minimum width=3.3cm,minimum height=2.0cm,thick},
  item/.style={circle,draw,inner sep=0.8pt,minimum size=6mm,font=\scriptsize,fill=white},
  lab/.style={font=\small,fill=white,inner sep=1.5pt,align=center}]
\node[bundle,fill=MidnightBlue!6] (Ai) at (0,0) {};
\node[font=\small,anchor=south] at (Ai.north) {bundle $A_i$ of the envious agent};
\node[bundle,fill=BrickRed!6] (Aj) at (6.4,0) {};
\node[font=\small,anchor=south] at (Aj.north) {bundle $A_j$ of the envied agent};
\node[draw,dashed,rounded corners=6pt,minimum width=4.0cm,minimum height=1.25cm] (Out) at (3.2,-2.85) {};
\node[font=\small,anchor=north] at (Out.south) {items held by other agents};
\node[item] (ci) at (-0.6,0.25) {$c$};
\node[item] at (0.55,-0.35) {};
\node[item] (gj) at (7.0,0.25) {$g$};
\node[item] at (5.85,-0.35) {};
\node[item] (go) at (2.45,-2.85) {$g'$};
\node[item] (co) at (3.95,-2.85) {$c'$};
\draw[->,thick,ForestGreen] (go) to[bend left=25] node[lab,pos=0.62,left=3pt] {$e_i^+$:\\add a good} (Ai.south east);
\draw[->,thick,ForestGreen] (ci.west) -- ++(-1.5,0) node[lab,anchor=east] {$e_i^-$:\\delete a chore};
\draw[->,thick,BrickRed] (co) to[bend right=25] node[lab,pos=0.62,right=3pt] {$e_j^+$:\\add a chore} (Aj.south west);
\draw[->,thick,BrickRed] (gj.east) -- ++(1.5,0) node[lab,anchor=west] {$e_j^-$:\\delete a good};
\end{tikzpicture}

\medskip
{\small
\begin{tabular}{@{}ll@{}}
\toprule
Criterion & Hypothetical edits that must suffice to eliminate $i$'s envy toward $j$\\
\midrule
EF1 & one deletion, from $A_i$ or from $A_j$\\
EF[1,1] & one deletion from $A_i$ together with one deletion from $A_j$\\
IEF1 & one edit of $A_i$, an addition or a deletion\\
XEF1 & one edit of $A_j$, an addition or a deletion\\
IXEF1 & one edit of $A_i$, and also, separately, one edit of $A_j$\\
\bottomrule
\end{tabular}}
\caption{One comparison between the bundle of an envious agent $i$ and the bundle of an agent $j$, with goods and chores as evaluated by agent $i$. For additive valuations, the useful one-item edits add a good to $A_i$, delete a chore from $A_i$, add a chore to $A_j$, and delete a good from $A_j$. An added item may be any item outside the edited bundle: it may be held by a third agent, as drawn, or belong to the other compared bundle. The edits are hypothetical, and the two edited bundles are evaluated separately, so the same item may be deleted from $A_j$ and added to $A_i$. The table lists the edits that each criterion allows; the labels $e_i^+,e_i^-,e_j^+,e_j^-$ are the coordinates of a repair budget (\Cref{sec:repair}).}
\label{fig:operations}
\end{figure}

\paragraph{IEF1 and XEF1 together.}
\Cref{fig:operations} shows the one-item edits on which the criteria above rely. We write IXEF1 for the conjunction of IEF1 and XEF1. An IXEF1 allocation is \emph{introspectively and extrospectively envy-free up to one item}: agent $i$'s envy toward agent $j$ can be eliminated by toggling one item in her own bundle and, separately, by toggling one item in $j$'s bundle. Our first main result answers the first question.

\Needspace{5\baselineskip}
\begin{restatable}[IXEF1 and fPO]{theorem}{ixefexistencemain}\label{thm:main}
Every additive mixed-manna instance admits a complete allocation that is IEF1, XEF1, and fPO.
\end{restatable}

IXEF1 coincides with EF1 for goods and for chores (\Cref{lem:pure-domains}). \Cref{thm:main} therefore also recovers the existence of EF1 and fPO allocations for goods \citep{BKV18} and for chores \citep{MaharaChores}.

\paragraph{What else is compatible with fPO?}
\Cref{thm:main} and the existence of EF[1,1] and fPO allocations \citep{CSV26} give two guarantees compatible with fPO, and the two are incomparable (\Cref{ex:incomparable}). Like EF1, both ask whether envy can be eliminated by hypothetical one-item edits. Is any other criterion of this kind, for instance one that combines features of both, also compatible with fPO? To answer this question for all such criteria at once, we introduce a framework that contains them.

\paragraph{The repair framework.}
Consider an agent $i$ who envies an agent $j$. A \emph{repair budget} specifies, for each of the two bundles, whether one item may be added to it and whether one item may be deleted from it. Its four coordinates are written $e_i^+,e_i^-,e_j^+,e_j^-\in\{0,1\}$. The \emph{repair predicate} for a budget asserts that some edits within the budget, applied hypothetically to the two original bundles and evaluated by agent $i$, eliminate her envy. A \emph{monotone repair criterion} is any combination of the $16$ repair predicates using AND and OR but not negation. Such a criterion sees a comparison only through its \emph{repair profile}, the set of budgets whose predicates hold, and it accepts every comparison whose profile contains a profile that it accepts. Envy-freeness, EF1, EF[1,1], IEF1, XEF1, and IXEF1 are all monotone repair criteria (\Cref{tab:criteria}). \Cref{sec:model} formalizes the framework and illustrates it with examples.

\paragraph{Two maximal guarantees.}
Our second main result shows that there is nothing beyond the two guarantees. Implications between criteria below refer to all comparisons that arise in additive instances. Common bounds on bundle sizes prescribe, for every number $n$ of agents and $m$ of items, a range $[\underline s,\overline s]$ of permitted bundle sizes with $\underline s\le\lfloor m/n\rfloor$ and $\lceil m/n\rceil\le\overline s$; balancedness is the narrowest such range. The bounds are effective if they exclude some allocation, and fPO within the bounds compares an allocation only with fractional allocations that obey the bounds (\Cref{sec:instances}).

\Needspace{6\baselineskip}
\begin{restatable}[The fPO frontier]{theorem}{frontiermain}\label{thm:frontier}
For additive mixed manna, a monotone repair criterion $F$ is compatible with fPO if and only if $\IXEF\Rightarrow F$ or $\EFmixed\Rightarrow F$. Under effective common bounds on bundle sizes, such as balancedness, $F$ is compatible with fPO within the bounds if and only if $\EFmixed\Rightarrow F$.
\end{restatable}

In particular, no monotone repair criterion strictly stronger than IXEF1, or strictly stronger than EF[1,1], is compatible with fPO, and effective bounds remove IXEF1 from the frontier. \Cref{fig:hasse} depicts the frontier without bounds; \Cref{sec:fpo-frontier} identifies the four weakest monotone repair criteria that are incompatible with fPO.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,
  ok/.style={draw=ForestGreen!70!black,fill=ForestGreen!15,rounded corners=3pt,inner sep=3pt,font=\small},
  okmax/.style={ok,very thick},
  bad/.style={draw=BrickRed!80!black,fill=BrickRed!10,rounded corners=3pt,inner sep=3pt,font=\small},
  badmin/.style={bad,very thick,dashed},
  imp/.style={->,thick,black!55}]
\node[bad] (EF) at (0,5.2) {EF};
\node[bad] (EF1) at (0,4.0) {EF1};
\node[bad] (JX) at (0,2.8) {IXEF1 $\land$ EF[1,1]};
\node[okmax] (IX) at (-3.4,1.6) {IXEF1};
\node[badmin] (Tp) at (0.2,1.6) {$\Thp$};
\node[badmin] (Tm) at (2.6,1.6) {$\Thm$};
\node[ok] (IEF) at (-4.6,0.3) {IEF1};
\node[ok] (XEF) at (-2.2,0.3) {XEF1};
\node[okmax] (EM) at (1.4,0.3) {EF[1,1]};
\node[badmin] (Tg) at (-5.4,3.6) {$\Thg$};
\node[badmin] (Tc) at (5.4,3.6) {$\Thc$};
\draw[imp] (EF) -- (EF1);
\draw[imp] (EF1) -- (JX);
\draw[imp] (JX) -- (IX);
\draw[imp] (JX) -- (Tp);
\draw[imp] (JX) -- (Tm);
\draw[imp] (IX) -- (IEF);
\draw[imp] (IX) -- (XEF);
\draw[imp] (Tp) -- (EM);
\draw[imp] (Tm) -- (EM);
\draw[imp] (EF) -- (Tg);
\draw[imp] (EF) -- (Tc);
\node[ok,anchor=west] (L1) at (2.9,0.3) {compatible};
\node[bad,anchor=west] (L2) at (5.1,0.3) {incompatible};
\end{tikzpicture}
\caption{Implications among some monotone repair criteria for additive mixed manna, with stronger criteria higher and arrows pointing to weaker criteria. Green criteria are compatible with fPO and red criteria are not. By \Cref{thm:frontier}, a criterion is compatible with fPO exactly when it lies below IXEF1 or below EF[1,1] (thick borders). Every incompatible criterion lies above one of the four dashed criteria, which are defined in \Cref{sec:fpo-frontier}.}
\label{fig:hasse}
\end{figure}

\paragraph{Why the frontier was not visible before.}
\Cref{tab:grid} records the corresponding frontier in each combination of a domain (goods, chores, or mixed manna) and an efficiency requirement (none, PO, or fPO). Outside the cell of \Cref{thm:frontier} and one open cell, the frontier has a unique maximal criterion, EF1.

\Needspace{6\baselineskip}
\begin{restatable}[The full frontier]{theorem}{gridmain}\label{thm:grid}
Let $\mathcal J$ be the class of additive goods instances, of additive chores instances, or of all additive mixed-manna instances. A monotone repair criterion $F$ is attainable on $\mathcal J$, meaning that every instance in $\mathcal J$ admits a complete allocation satisfying $F$, if and only if $\EFone\Rightarrow F$ on $\mathcal J$. For goods and for chores, the same holds when PO or fPO is required in addition.
\end{restatable}

For goods and for chores, the comparisons that can arise form a chain of five types, so every monotone criterion is a threshold on this chain. For mixed manna without efficiency, a single good and a single chore already force EF1. The two incomparable maximal guarantees are thus a joint consequence of mixed manna, fractional efficiency, and the absence of bundle-size constraints.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l>{\centering\arraybackslash}p{3.4cm}>{\centering\arraybackslash}p{3.4cm}>{\centering\arraybackslash}p{3.9cm}@{}}
\toprule
 & No efficiency & PO & fPO\\
\midrule
Goods & EF1 \citep{LMMS04} & EF1 \citep{CKMPSW19} & EF1 \citep{BKV18}\\
Chores & EF1 \citep{ACIW22} & EF1 \citep{MaharaChores} & EF1 \citep{MaharaChores}\\
Mixed manna & EF1 \citep{ACIW22} & open & IXEF1 and EF[1,1] \\
\bottomrule
\end{tabular}
\caption{Maximal monotone repair criteria compatible with each efficiency requirement in each domain. The citations give existence; maximality is \Cref{thm:grid} and, for mixed manna with fPO, \Cref{thm:frontier}, whose IXEF1 existence is \Cref{thm:main} and whose EF[1,1] existence is due to \citet{CSV26}. In the open cell, the maximal criteria lie between those of the fPO cell and EF1 (\Cref{sec:po}).}
\label{tab:grid}
\end{table}

The open cell, mixed manna with ordinary Pareto optimality, contains a well-known open question: are EF1 and PO always compatible \citep{LLSW24}? Its frontier lies between the frontier of \Cref{thm:frontier} and the set of criteria implied by EF1 (\Cref{sec:po}), and we give evidence that it differs from the fPO frontier.

\Needspace{6\baselineskip}
\begin{restatable}[Separating PO from fPO]{theorem}{nonnegmain}\label{thm:nonneg}
For arbitrary real additive valuations, if some complete integral allocation gives every agent nonnegative utility, then some complete allocation is EF1 and PO.
\end{restatable}

In the same regime, EF1 can be incompatible with fPO (\Cref{sec:po}). A similar gap between PO and fPO appears in the best-of-both-worlds problem of \citet{AFSV24}: for goods, ex-ante proportionality, ex-post EF1, and ex-post fPO can be incompatible, while for three or more agents it is open whether ex-ante envy-freeness, ex-post EF1, and ex-post PO are compatible; for two agents, \citet{Aziz26} proves compatibility even with ex-post EFX and PO.

\paragraph{Beyond additive valuations.}
The repair predicates are defined for arbitrary valuations, but beyond additivity the frontier for PO collapses.

\Needspace{5\baselineskip}
\begin{restatable}[Submodular valuations]{theorem}{submodularmain}\label{thm:submodular}
For monotone submodular valuations over goods, the only monotone repair criterion compatible with PO is the trivial criterion, which accepts every comparison. The same holds for balanced allocations and Pareto optimality among balanced allocations.
\end{restatable}

Without bundle-size constraints, two agents with coverage valuations over six goods already suffice, and six goods are the minimum: EF1 and PO are compatible for two agents with monotone submodular valuations over at most five goods \citep{CN26}, and every comparison satisfying EF1 has a nonempty repair profile. The impossibility applies to every efficiency notion that implies PO and to every class of valuations containing these coverage valuations.

\paragraph{Computation.}
Our computational results concern the allocation search problems themselves. PPAD is the class of total search problems reducible to finding another endpoint of a directed graph specified by circuits, given one known endpoint.

\Needspace{5\baselineskip}
\begin{restatable}[PPAD membership]{theorem}{ppadmembershipmain}\label{thm:ppad}
For additive rational mixed manna, computing a complete IXEF1 and fPO allocation belongs to PPAD.
\end{restatable}

For balanced allocations, \citet{CSV26} prove that computing a balanced EF[1,1] allocation that is fPO among balanced allocations is PPAD-complete. The hardness persists, even with a constant multiplicative error in EF[1,1], when fPO is weakened to Pareto optimality among balanced integral allocations \citep{CSV26add}. Padding with zero-valued items, used by \citet{KM26} for EF1 and fPO allocations of goods, reduces the unconstrained EF[1,1] and fPO problem to the balanced one \citep{CSV26}, so the former also belongs to PPAD. The reduction does not transfer hardness, but \citet{ChoresPPAD26} proves that both unconstrained problems, computing an IXEF1 and fPO allocation and computing an EF[1,1] and fPO allocation, are PPAD-hard and hence PPAD-complete. Hardness holds already for chores, where both criteria coincide with EF1.

For a fixed number of agents, we obtain strongly polynomial-time algorithms: their number of arithmetic operations is independent of the magnitudes of the values, and intermediate numbers have polynomial encoding length.

\Needspace{5\baselineskip}
\begin{restatable}[A fixed number of agents]{theorem}{fixedagentsmain}\label{thm:fixed-agents}
For additive rational mixed manna, a complete IXEF1 and fPO allocation and a complete EF[1,1] and fPO allocation can each be computed with $(mn)^{O(n)}$ arithmetic operations on rational numbers of encoding length polynomial in $L$. Consequently, for every fixed number $n$ of agents, both can be computed in strongly polynomial time.
\end{restatable}

In particular, both algorithms run in $(mn)^{O(n)}\poly(L)$ time. By \Cref{thm:frontier}, every monotone repair criterion compatible with fPO is implied by IXEF1 or by EF[1,1], so \Cref{thm:ppad,thm:fixed-agents} extend to every such criterion (\Cref{sec:consequences}).

\subsection{Techniques}\label{sec:techniques}

\paragraph{Benefit lists and interlacing.}
Strictly positive welfare weights assign each item to an agent maximizing its weighted value, and such support characterizes fPO \citep{SS22}. As in earlier work \citep{IM26,BV26,LLTZ26}, we apply the Knaster--Kuratowski--Mazurkiewicz (KKM) theorem over the simplex of agent weights to obtain common weights together with a witness allocation for each agent. The difficulty is to make the witnesses compatible. Following \citet{CSV26}, we add a small secondary score that rewards spreading high prices evenly across bundles, which forces the witnesses to interlace. \citet{CSV26} apply this score separately to owned goods and to owned chores. For IXEF1, we instead attach to each agent a single \emph{benefit list}: the prices of the goods she owns together with the relief from each chore she does not own. A flow network for signed prefixes shows that score maximizers interlace in these lists: at every price threshold, an agent's counts in any two witnesses differ by at most one.

\paragraph{A potential for all violations.}
Interlaced benefit lists yield one number per agent, a potential, such that every IXEF1 violation in every witness goes from an agent of smaller potential to an agent of larger potential. The crux is a statement about each price threshold separately. Suppose that at some threshold the envious agent's benefit count is at the lower of its two possible levels and the envied agent's count is at the higher one. Then either a permitted deletion reaches the threshold, or the threshold is reached both by a good outside the two bundles that is tight for the envious agent and by a chore outside the two bundles. These are exactly the two additions that IXEF1 permits. Integrating over thresholds bounds the price gap by the difference of the potentials plus the largest permitted correction; the potentials absorb the part of the gap that no single item covers.

\paragraph{Flow labels with a weight hierarchy.}
As \citet{CSV26} do, we label each weight vector by an agent minimizing the divergence of a flow of weighted fairness violations. We add flow from agents of much smaller weight to agents of larger weight. This correction is piecewise linear in the weights: it is zero unless the ratio of the two weights exceeds $\kappa^n$, and linear beyond that threshold, whereas in the witness allocations every violation goes between agents whose weight ratio is at least $1/\kappa$. It enforces the KKM boundary condition, and since weight ratios multiply to one around a cycle, it creates no directed cycle together with the violations. A source of the acyclic union of the violation graphs then selects a witness without violations, which is IXEF1. The argument works with the original values, including ties, and uses neither auxiliary items nor augmenting trees.

\paragraph{A monotone classification.}
For additive valuations, a repair predicate holds exactly when the envy gap is at most the sum of the best corrections permitted by the budget (\Cref{lem:additive}). Each comparison is therefore summarized by an upward-closed set of budgets, its repair profile, and a monotone criterion that accepts a profile accepts every larger profile. The classification needs only five distinguished profiles. A criterion is implied by IXEF1 exactly when it accepts three of them, which arise from a single good, from a single chore, and from a comparison that separates IXEF1 from EF[1,1]; it is implied by EF[1,1] exactly when it accepts the other two, which describe the weakest ways to satisfy EF[1,1]. For each of the latter two profiles, there is a four-item instance in which every EF[1,1] and fPO allocation has a comparison whose profile is contained in that profile, and monotonicity completes the argument. Under effective bounds on bundle sizes, exchanging a mass-one mixture of a large good and a large chore for a single item respects the bounds; this yields, for each of the two profiles, an instance in which every allocation that is fPO within the bounds has such a comparison.

\paragraph{From existence to computation.}
For PPAD membership, we follow the finite-witness method of \citet{CSV26}. A flow network computes a score-maximizing allocation, and linear inequalities certify that a fixed witness remains valid as the weights vary. The computational KKM lemma of \citet{CSV26} finds common witnesses, and exact rational linear programming removes the remaining error before the potential selects the answer. With few agents, a small perturbation preserves fairness and fPO for the original values while making every graph of tied owners a forest, so that each candidate weight vector supports at most $2^{n-1}$ allocations.

\subsection{Our contributions}\label{sec:contributions}

The closest prior works are those of \citet{BV26} and \citet{CSV26}. From \citet{BV26} we take the criteria IEF1 and XEF1 and the use of the KKM theorem over positive welfare weights with a positive floor; the first two terms of our labels mirror their two extremal price labels. A positive floor on the weights also appears in the KKM arguments of \citet{BHSS25} for mixed manna and of \citet{MaharaChores} for chores. The KKM theorem over the simplex of agent weights was used earlier by \citet{IM26}, and \citet{LLTZ26} use the same overall template for mixed manna, namely a sign reduction, KKM over welfare weights, perturbed maximizers, consolidation of several witnesses, and a limiting argument, to prove that weighted envy-freeness up to one transfer is compatible with fPO. The two constructions of \citet{BV26}, for IEF1 and for XEF1, use different labels, different auxiliary items, and different augmenting procedures (\Cref{sec:existence}). We replace all of these with one label. From \citet{CSV26} we take the secondary score rewarding evenly spread prices, flow-based KKM labels, common potentials, and the selection of a witness at a source of an acyclic graph of violations, as well as their computational KKM lemma, Pareto-improvement gap, and padding reduction; the padding reduction extends that of \citet{KM26} for EF1 and fPO allocations of goods. The following are new: benefit lists combining owned goods with relief from unowned chores, and their interlacing; the common potential for IXEF1 violations, which handles both halves of IXEF1 in all witnesses at once and must produce two items outside the compared bundles rather than items inside them; the weight hierarchy, which yields exact rather than approximate fairness at the KKM point; the repair framework and \Cref{thm:frontier,thm:grid,thm:nonneg,thm:submodular}, where the construction behind \Cref{thm:submodular} adapts one of \citet{CN26}; and the algorithms of \Cref{sec:computation}.

\subsection{Related work}\label{sec:related}

\paragraph{EF1 and Pareto optimality.}
For additive goods, maximum Nash welfare yields EF1 and PO \citep{CKMPSW19}, and \citet{BKV18} establish EF1 and fPO existence and compute EF1 and PO allocations in pseudopolynomial time. For chores, \citet{MaharaChores} establishes EF1 and fPO existence. For mixed manna, \citet{ACIW22} give a polynomial-time EF1 algorithm and prove that EF1 and PO are compatible for two agents, and \citet{GS24} give weighted EF1 and fPO allocations for two agents. \citet{AW20} obtain EFX, and hence EF1, together with PO for absolute identical utilities and for utilities in $\{-\alpha,0,\beta\}$. Whether EF1 and PO are compatible for mixed manna and three or more agents is open \citep{LLSW24}, and EF1 and fPO can be incompatible \citep{MS26}. \citet{BV26} prove that IEF1 and XEF1 are each compatible with fPO, and \citet{BHSS25} prove, also with the KKM theorem, that there are a PO allocation and a common set $R$ of at most $n-1$ items such that, for each agent $i$, some reassignment of $R$ makes $i$ envy-free; this criterion lies outside the repair framework. Beyond additive valuations, EF1 and PO can be incompatible already for two agents with monotone submodular valuations over goods \citep{MS26}. \citet{CN26} give a six-good counterexample with coverage valuations and prove that $\frac23$-EF1 and PO allocations exist for every two-agent instance with monotone submodular valuations over goods, and EF1 and PO allocations exist when there are at most five goods.

\paragraph{Relaxations of EF1 for mixed manna.}
The criterion EF[1,1] was introduced by \citet{Shoshan23}, whose definition also restricts the two deleted items to a common category of items and who also define the unrestricted variant used here; the criterion is used by \citet{Igarashi24} in a model with two-sided preferences. \citet{CSV26} prove that every instance admits a balanced allocation that is EF[1,1] and balanced-fPO, which yields unconstrained existence through padding with zero-valued items. Hypothetical additions to the envied bundle also appear in the EF1$\pm$ criterion of \citet{Aleksandrov22}, which permits adding to the envied bundle an item that the envious agent considers bad in her own bundle; for additive valuations this coincides with deleting that item from her own bundle. The repair framework allows additions of arbitrary items outside the edited bundle, including items held by third agents, which is what distinguishes IXEF1 from EF1. \citet{AMS20} give a strongly polynomial-time algorithm for weighted proportionality up to one item (PROP1) and fPO for mixed manna with unequal entitlements. Under IEF1, an agent's corrected own bundle is worth at least every original bundle and hence at least their average, so \Cref{thm:main} gives PROP1 together with fPO for equal entitlements; their guarantee covers unequal entitlements and comes with a strongly polynomial-time algorithm. Fairness up to one transfer, which moves a single item between the two compared bundles, is studied by \citet{GS24}, and \citet{LLTZ26} prove that weighted envy-freeness up to one transfer is compatible with fPO for mixed manna; a transfer couples a deletion from one bundle with an addition of the same item to the other, and \Cref{rem:transfer} shows that the resulting criterion is not a monotone repair criterion. \citet{GS26} classify implications among named fairness notions across goods, chores, and mixed manna. Their implications hold between criteria on whole allocations, whereas \Cref{thm:frontier,thm:grid} classify, for an entire class of pairwise criteria, which ones are universally compatible with efficiency.

\paragraph{Divisible mixed manna.}
\citet{BMSY17} prove that competitive divisions of a mixed manna exist and are envy-free and Pareto optimal, and distinguish instances in which some division gives every agent positive utility from those in which none does. \Cref{thm:nonneg} is an indivisible analogue of the positive case; its proof uses a similar idea, maximizing a product of utilities among allocations that keep every utility nonnegative. \citet{GM20} compute a competitive division of a mixed manna in polynomial time when the number of agents or items is constant. For divisible chores, computing an exact competitive equilibrium of a Fisher market with linear disutilities belongs to CLS \citep{CGMM22}. \citet{LMTYZ26} and \citet{KMN26} prove that it is CLS-hard, the latter even when the earning requirements take only the values $1$ and $2^k$. \citet{Divisible26} proves that computing an exact competitive equilibrium with equal incomes is CLS-complete, both for chores and for mixed manna. \citet{SS22} characterize fPO divisions of mixed manna by consumption graphs and by positive supporting weights.

\paragraph{Exact computation.}
For a fixed number of agents, \citet{MaharaFixed} computes EF1 and fPO allocations of goods, and \citet{MaharaChores} computes EF1 and PO allocations of chores in polynomial time, also for weighted EF1 with unequal entitlements. For goods, EF1 and fPO allocations can be computed in strongly polynomial time for an arbitrary number of agents, and with $O(m\log^{n-1}(m+1))$ arithmetic operations for every fixed $n$ \citep{Goods26}. \citet{CSV26} show that computing a balanced allocation that is EF[1,1] and balanced-fPO is PPAD-complete and solvable in $(nm)^{O(n)}\poly(L)$ time, which also yields an unconstrained algorithm for every fixed $n$. Polynomial-time algorithms are also known under restrictions other than the number of agents. \citet{GMQ24} give weighted EF1 and fPO for chores with three valuation types or two chore types, and \citet{GS24} give weighted EF1 and fPO for two mixed-manna agents; these algorithms handle unequal entitlements, and the results for few valuation or chore types allow arbitrarily many agents. \citet{GMQ23} give EF1 and fPO for three agents and for two distinct disutility functions, all for chores, and claim EFX and fPO for three agents with bivalued disutilities.\footnote{\Cref{app:garg-audit} documents a gap in their printed three-agent termination argument and an instance on which their displayed bivalued EFX algorithm returns an allocation that is not even EF1. These issues concern the stated arguments and algorithms; the three-agent EF1 and fPO guarantee is independently covered by \citet{GMQ24}.}

\paragraph{Ex-ante and ex-post fairness.}
\citet{AFSV24} study randomized allocations of goods that are fair before and after the randomization. They prove that ex-ante proportionality, ex-post EF1, and ex-post fPO can be incompatible, and leave open whether ex-ante envy-freeness, ex-post EF1, and ex-post PO are compatible. \citet{Aziz26} proves compatibility for two agents, even with ex-post EFX and PO; the question remains open for three or more agents. As with \Cref{thm:nonneg}, the distinction between PO and fPO may decide existence there.

\section{Model}\label{sec:model}

\subsection{Instances, allocations, and efficiency}\label{sec:instances}

There is a set $N=[n]$ of agents and a finite set $M$ of $m$ indivisible items. Agent $i$ has an additive valuation $v_i$, with $v_i(S)=\sum_{o\in S}v_i(o)$ for $S\subseteq M$, where item values may be positive, negative, or zero. An instance is a \emph{goods instance} if all values are nonnegative, a \emph{chores instance} if all values are nonpositive, and a \emph{mixed-manna instance} in general. A complete allocation $A=(A_1,\ldots,A_n)$ is a partition of $M$, where $A_i$ is the bundle of agent $i$; all allocations below are complete unless stated otherwise. A fractional allocation $x$ assigns $x_{io}\ge0$ of each item $o$ to each agent $i$, with $\sum_ix_{io}=1$, and agent $i$'s utility is $v_i(x_i)=\sum_ox_{io}v_i(o)$. An allocation is \emph{envy-free} if $v_i(A_i)\ge v_i(A_j)$ for all agents $i,j$. An allocation is \emph{Pareto optimal} (PO) if no complete integral allocation weakly improves every agent's utility and strictly improves some agent's utility, and \emph{fractionally Pareto optimal} (fPO) if no fractional allocation does so. Every fPO allocation is PO.

For weights $\lambda\in\R_{>0}^n$, write $q_i(o)=\lambda_iv_i(o)$ for the weighted value of item $o$ to agent $i$, and $p_o=\max_iq_i(o)$ for its \emph{price}; for $S\subseteq M$ put $p(S)=\sum_{o\in S}p_o$. An allocation $A$ is \emph{supported} by $\lambda$ if $q_i(o)=p_o$ for every agent $i$ and every $o\in A_i$, that is, if it maximizes the weighted welfare $\sum_i\lambda_iv_i(x_i)$ over all fractional allocations $x$. A supported allocation satisfies $q_i(A_i)=p(A_i)$ for every $i$, and $q_i(S)\le p(S)$ for every agent $i$ and every $S\subseteq M$.

\begin{proposition}[{\citealp{SS22}}]\label{prop:positive-support}
A complete allocation is fPO if and only if it is supported by strictly positive weights.
\end{proposition}

We write $\Delta_{n-1}=\{w\in\R_{\ge0}^n:\sum_iw_i=1\}$ for the standard simplex and $\supp(w)=\{i:w_i>0\}$. The following form of the KKM theorem is the topological step of our existence proof.

\begin{lemma}[KKM theorem; \citealp{KKM29}]\label{lem:kkm-standard}
Let $C_1,\ldots,C_n$ be closed subsets of $\Delta_{n-1}$. Suppose that every $w\in\Delta_{n-1}$ belongs to $C_i$ for some $i\in\supp(w)$. Then $\bigcap_iC_i\ne\varnothing$.
\end{lemma}

An allocation is \emph{balanced} if its bundle sizes differ by at most one. More generally, \emph{common bounds} on bundle sizes assign to every number $n$ of agents and $m$ of items integers $\underline s\le\lfloor m/n\rfloor$ and $\overline s\ge\lceil m/n\rceil$. An allocation \emph{obeys} the bounds if all its bundle sizes lie in $[\underline s,\overline s]$, and an allocation obeying them is \emph{fPO within the bounds} if no fractional allocation in which every agent receives a total mass in $[\underline s,\overline s]$ weakly improves every agent's utility and strictly improves some agent's utility. Balancedness is the case $\underline s=\lfloor m/n\rfloor$ and $\overline s=\lceil m/n\rceil$, and fPO within these bounds is the balanced-fPO of \citet{CSV26}. The bounds are \emph{effective} if, for some $n$ and $m$, they exclude some allocation, that is, $\overline s<m$, or $n\ge2$ and $\underline s\ge1$. For an allocation obeying the bounds, fPO implies fPO within the bounds, but not conversely: with two goods worth $1$ to one agent and $0$ to another, every balanced allocation is balanced-fPO, yet giving both goods to the first agent is a Pareto improvement. For computational results, $L$ is the binary encoding length of the rational valuation table.

\subsection{The repair framework}\label{sec:repair}

Fix an allocation $A$ and an ordered pair $(i,j)$ of distinct agents, and consider $i$'s envy toward $j$. A \emph{repair budget} is a vector $\vec e\in\{0,1\}^4$. For the pair $(i,j)$ we label its coordinates by role,
\[
\vec e=(e_i^+,e_i^-,e_j^+,e_j^-):
\]
for $k\in\{i,j\}$, the coordinates $e_k^+$ and $e_k^-$ bound the numbers of items that may be added to $A_k$ and deleted from $A_k$, respectively. The subscripts $i$ and $j$ refer to the envious and the envied bundle, not to particular agents, so the same budget applies to every ordered pair. The \emph{repair predicate} $R_{\vec e}(A,i,j)$ holds if there are sets $A_k^+\subseteq M\setminus A_k$ and $A_k^-\subseteq A_k$, with $|A_k^+|\le e_k^+$ and $|A_k^-|\le e_k^-$ for $k\in\{i,j\}$, such that
\begin{equation}\label{eq:repair}
v_i\bigl((A_i\setminus A_i^-)\cup A_i^+\bigr)\ \ge\ v_i\bigl((A_j\setminus A_j^-)\cup A_j^+\bigr).
\end{equation}
We name a budget by its coordinates equal to one. For example, $R_{e_i^-e_j^-}$ denotes $R_{\vec e}$ with $e_i^-=e_j^-=1$ and $e_i^+=e_j^+=0$; it permits deleting one item from each bundle. The predicate $R_{\vec0}$ asserts that $i$ does not envy $j$. \Cref{fig:operations} illustrates the four operations. The \emph{repair profile} of the comparison is the set of budgets that repair it,
\[
\rho_{ij}(A)=\bigl\{\vec e\in\{0,1\}^4:R_{\vec e}(A,i,j)\text{ holds}\bigr\}.
\]
For every valuation, the profile is \emph{upward closed}: if $\vec e\in\rho_{ij}(A)$ and $\vec e\le\vec e'$ coordinatewise, then $\vec e'\in\rho_{ij}(A)$, because every choice of edit sets permitted by $\vec e$ is permitted by $\vec e'$.

\begin{definition}[Monotone repair criteria]\label{def:criteria}
A \emph{monotone repair criterion} is a monotone Boolean function $F$ of the $16$ repair predicates. It \emph{accepts} a set $\rho\subseteq\{0,1\}^4$ of budgets if $F$ evaluates to one when exactly the predicates $R_{\vec e}$ with $\vec e\in\rho$ hold. An allocation $A$ satisfies $F$ if $F$ accepts $\rho_{ij}(A)$ for every ordered pair $(i,j)$ of distinct agents.
\end{definition}

Equivalently, a monotone repair criterion is a formula that combines repair predicates, and the constants true and false, using $\land$ and $\lor$ but no negation: every such formula defines a monotone function, and every monotone Boolean function is the disjunction, over its minimal accepted inputs, of the conjunction of the corresponding predicates. Examples are $R_{e_i^-}\lor R_{e_j^-}$, $R_{e_i^-e_j^-}\land(R_{e_i^+}\lor R_{e_i^-e_j^+})$, and $(R_{e_i^+}\lor R_{e_i^-})\land R_{e_j^-}$. Two monotonicity properties are at work. A larger budget is easier to satisfy, which is the upward closure of profiles and holds by definition. A larger profile is easier to satisfy, which is the restriction on $F$: if $F$ accepts $\rho$ and $\rho\subseteq\rho'$, then $F$ accepts $\rho'$. Thus a criterion never rejects a comparison because its envy became easier to repair. A criterion is evaluated separately on each ordered pair, so a witness for one pair need not work for another pair.

\Cref{tab:criteria} expresses familiar criteria in the framework. Envy-freeness permits no edit. EF1 asks whether one of the two deletions suffices on its own, whereas EF[1,1] permits both deletions in the same comparison. IEF1 and XEF1 permit toggling one item in the envious and in the envied bundle, respectively: adding an item outside the bundle or deleting an item inside it. Thus IXEF1 asks for an edit of the envious bundle that suffices on its own and, separately, for an edit of the envied bundle that suffices on its own.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lll@{}}
\toprule
Criterion & Formula & Permitted repairs of $i$'s envy toward $j$\\
\midrule
EF & $R_{\vec0}$ & none\\
EF1 & $R_{e_i^-}\lor R_{e_j^-}$ & delete one item from $A_i$, or delete one item from $A_j$\\
EF[1,1] & $R_{e_i^-e_j^-}$ & delete one item from $A_i$ and one item from $A_j$\\
IEF1 & $R_{e_i^+}\lor R_{e_i^-}$ & toggle one item in $A_i$\\
XEF1 & $R_{e_j^+}\lor R_{e_j^-}$ & toggle one item in $A_j$\\
IXEF1 & $(R_{e_i^+}\lor R_{e_i^-})\land(R_{e_j^+}\lor R_{e_j^-})$ & toggle one item in $A_i$; separately, toggle one item in $A_j$\\
\bottomrule
\end{tabular}
\caption{Familiar fairness criteria as monotone repair criteria. The rows for IEF1 and XEF1 are pairwise forms of the definitions of \citet{BV26}; \Cref{prop:equivalence} shows that they are equivalent to those definitions.}
\label{tab:criteria}
\end{table}

\begin{definition}[IXEF1]\label{def:ixef}
An allocation $A$ is \emph{introspectively and extrospectively envy-free up to one item} (IXEF1) if, for every pair of distinct agents $i,j$, there are sets $S,T\subseteq M$ with $|S|,|T|\le1$ such that $v_i(A_i\triangle S)\ge v_i(A_j)$ and $v_i(A_i)\ge v_i(A_j\triangle T)$.
\end{definition}

Toggling at most one item of $A_i$ either changes nothing, deletes an item of $A_i$, or adds an item outside $A_i$. Hence the first inequality of \Cref{def:ixef} is $R_{\vec0}\lor R_{e_i^-}\lor R_{e_i^+}$, which equals $R_{e_i^+}\lor R_{e_i^-}$ because $R_{\vec0}$ implies every repair predicate. Likewise, the second inequality is $R_{e_j^+}\lor R_{e_j^-}$, so IXEF1 is the criterion in the last row of \Cref{tab:criteria}.

\paragraph{Additive form.}
For additive valuations, every repair predicate reduces to one inequality. For the pair $(i,j)$ in allocation $A$, let $\Delta_{ij}=v_i(A_j)-v_i(A_i)$ be the envy gap and define the four best single corrections, all evaluated by agent $i$:
\begin{equation}\label{eq:corrections}
\begin{aligned}
\delta_i^+&=\max\bigl(\{0\}\cup\{v_i(o):o\notin A_i\}\bigr),&\qquad \delta_i^-&=\max\bigl(\{0\}\cup\{-v_i(o):o\in A_i\}\bigr),\\
\delta_j^+&=\max\bigl(\{0\}\cup\{-v_i(o):o\notin A_j\}\bigr),&\qquad \delta_j^-&=\max\bigl(\{0\}\cup\{v_i(o):o\in A_j\}\bigr).
\end{aligned}
\end{equation}
These are the largest value of a good that can be added to $A_i$, the largest magnitude of a chore in $A_i$, the largest magnitude of a chore that can be added to $A_j$, and the largest value of a good in $A_j$. Write $\vec\delta=(\delta_i^+,\delta_i^-,\delta_j^+,\delta_j^-)$.

\begin{lemma}\label{lem:additive}
For additive valuations, $R_{\vec e}(A,i,j)$ holds if and only if $\Delta_{ij}\le\vec e\cdot\vec\delta$. Moreover, $\delta_i^+\ge\delta_j^-$ and $\delta_j^+\ge\delta_i^-$.
\end{lemma}
\begin{proof}
In \Cref{eq:repair}, the sets $A_i^+\subseteq M\setminus A_i$ and $A_i^-\subseteq A_i$ are disjoint and can be chosen independently, and the same holds for $A_j^+,A_j^-$; the choices for the two bundles are also independent. By additivity, the largest attainable left side is $v_i(A_i)+e_i^+\delta_i^++e_i^-\delta_i^-$, attained by adding a most valuable item outside $A_i$ if it has positive value and deleting a chore of largest magnitude if one exists, within the budget. Similarly, the smallest attainable right side is $v_i(A_j)-e_j^+\delta_j^+-e_j^-\delta_j^-$. The predicate holds exactly when the first is at least the second. For the inequalities, $A_j\subseteq M\setminus A_i$ gives $\delta_i^+\ge\delta_j^-$, and $A_i\subseteq M\setminus A_j$ gives $\delta_j^+\ge\delta_i^-$.
\end{proof}

By \Cref{lem:additive}, EF1 holds for the pair exactly when $\Delta_{ij}\le\max(\delta_i^-,\delta_j^-)$, and EF[1,1] exactly when $\Delta_{ij}\le\delta_i^-+\delta_j^-$. For IXEF1, the pair condition is $\Delta_{ij}\le\min\bigl(\max(\delta_i^+,\delta_i^-),\max(\delta_j^+,\delta_j^-)\bigr)$. If $\delta_i^+\le\delta_i^-$ or $\delta_j^+\le\delta_j^-$, this minimum is at most $\max(\delta_i^-,\delta_j^-)$; otherwise it equals $\min(\delta_i^+,\delta_j^+)$. Since the minimum is at least $\max(\delta_i^-,\delta_j^-)$ by the inequalities of \Cref{lem:additive}, we obtain
\begin{equation}\label{eq:ixef}
\IXEF\iff\Delta_{ij}\le\max\bigl\{\delta_i^-,\ \delta_j^-,\ \min(\delta_i^+,\delta_j^+)\bigr\}\quad\text{for all distinct }i,j.
\end{equation}
Thus an IXEF1 comparison either satisfies EF1 or satisfies $\Delta_{ij}\le\delta_i^+$ and $\Delta_{ij}\le\delta_j^+$ with $\delta_i^+>\delta_j^-$ and $\delta_j^+>\delta_i^-$. In the second case, the items attaining $\delta_i^+$ and $\delta_j^+$ lie outside $A_i\cup A_j$: there are a good $g$ and a chore $c$, both held by third agents, such that $v_i(A_i\cup\{g\})\ge v_i(A_j)$ and $v_i(A_i)\ge v_i(A_j\cup\{c\})$. Each of the two additions eliminates the envy on its own; they are not applied together.

\begin{lemma}\label{lem:pure-domains}
For goods instances, for chores instances, and for instances with two agents, IXEF1 coincides with EF1.
\end{lemma}
\begin{proof}
EF1 implies IXEF1 by \Cref{eq:ixef}. Conversely, consider an IXEF1 pair that violates EF1. By the preceding paragraph, $\delta_i^+>0$ and $\delta_j^+>0$, and some items outside $A_i\cup A_j$ attain them. This is impossible in a goods instance, where $\delta_j^+=0$, in a chores instance, where $\delta_i^+=0$, and with two agents, where no item lies outside $A_i\cup A_j$.
\end{proof}

\Cref{def:ixef} is the conjunction of IEF1 and XEF1 as defined by \citet{BV26}. Their IEF1 requires one toggle of $A_i$ that works against every other bundle simultaneously, while their XEF1 requires a toggle of $A_j$ for each ordered pair.

\begin{proposition}\label{prop:equivalence}
An allocation is IXEF1 if and only if it is both IEF1 and XEF1.
\end{proposition}
\begin{proof}
XEF1 is exactly the second half of \Cref{def:ixef}. For the first half, the largest value of $v_i(A_i\triangle S)$ over $|S|\le1$ is $v_i(A_i)+\max(\delta_i^+,\delta_i^-)$, and neither $\delta_i^+$ nor $\delta_i^-$ depends on $j$. A toggle attaining this maximum therefore works against every $j$ for which some toggle does, so the pairwise condition for all $j$ is equivalent to IEF1.
\end{proof}

\begin{example}[A single good]\label{ex:one-good}
Two agents value one good $g$ at $1$. Let $A_1=\varnothing$ and $A_2=\{g\}$. For the pair $(1,2)$, $\Delta_{12}=1$ and $\vec\delta=(1,0,0,1)$: the good can be added to $A_1$ or deleted from $A_2$. By \Cref{lem:additive}, $R_{\vec e}$ holds exactly when $e_1^+=1$ or $e_2^-=1$. Thus the allocation is EF1, EF[1,1], and IXEF1, but not envy-free, and it violates $R_{e_i^-e_j^+}$, which permits deleting a chore from $A_1$ and adding a chore to $A_2$. Every allocation of this instance is of this form up to renaming the agents.
\end{example}

\begin{example}[IXEF1 and EF[1,1] are incomparable]\label{ex:incomparable}
Two agents have identical values $v(c)=-1$ and $v(g)=1$; this instance appears in \citet{Igarashi24}, who credit the underlying observation to \citet{Shoshan23}. Give $c$ to agent $1$ and $g$ to agent $2$. For the pair $(1,2)$, $\Delta_{12}=2$ and $\vec\delta=(1,1,1,1)$. Deleting both items gives $R_{e_i^-e_j^-}$, so the allocation is EF[1,1]. Each single toggle corrects only $1$, so $R_{e_i^+}\lor R_{e_i^-}$ fails and the allocation is not IXEF1. Every balanced allocation of this instance has the same form, so IXEF1 is incompatible with balancedness, even for two identical additive valuations and without an efficiency requirement.

Conversely, let $A_1=\varnothing$, $A_2=\{a,b\}$, and $A_3=\{g,c\}$, where agent $1$ has values $(1,1,2,-2)$ for $(a,b,g,c)$ and agents $2$ and $3$ value every item at zero. For the pair $(1,2)$, $\Delta_{12}=2$ and $\vec\delta=(2,0,2,1)$. Adding $g$ to $A_1$ and adding $c$ to $A_2$ each eliminate the envy, so this pair satisfies IXEF1. All other pairs are envy-free, so the allocation is IXEF1. It is not EF[1,1], since $\delta_1^-+\delta_2^-=1<2$: agent $1$ has no item to delete, and deleting $a$ or $b$ leaves value $1$ in the target bundle.
\end{example}

\begin{remark}[Coupled edits]\label{rem:transfer}
The repair predicates evaluate the two edited bundles separately, so an addition and a deletion never need to involve the same item. Coupling them changes the criterion. With equal entitlements, a \emph{transfer} moves one item between $A_i$ and $A_j$, and envy-freeness up to one transfer asks that some transfer eliminate $i$'s envy toward $j$. For additive valuations, the useful transfers move a good from $A_j$ to $A_i$ or a chore from $A_i$ to $A_j$, and each reduces $\Delta_{ij}$ by twice the magnitude of the moved item's value to $i$, so one transfer repairs the comparison exactly when $\Delta_{ij}\le2\max(\delta_i^-,\delta_j^-)$. This condition is not determined by the repair profile. For $k\in\{2,3\}$, let agent $i$ have an empty bundle, let $A_j$ consist of $k$ goods of value $1$ to $i$, and let a third agent hold a good of value $k$ and a chore of value $-k$ to $i$. Then $\Delta_{ij}=k$ and $\vec\delta=(k,0,k,1)$, so by \Cref{lem:additive} the profile is $\{\vec e:e_i^+=1\text{ or }e_j^+=1\}$ for both values of $k$, whereas one transfer repairs the comparison for $k=2$ but not for $k=3$. Hence envy-freeness up to one transfer is not a function of the $16$ repair predicates, and in particular it is not a monotone repair criterion.
\end{remark}

\section{IEF1 and XEF1 together with fPO}\label{sec:existence}

This section proves our first main result.

\ixefexistencemain*

\paragraph{The constructions of Barman and Verma.}
\citet{BV26} prove their two existence theorems by applying the KKM theorem to the simplex of welfare weights. For IEF1, they perturb the nonzero values, add one auxiliary item valued equally by all agents, and label a weight vector by the agents who receive a bundle of maximum price in some welfare-maximizing allocation. At a common point of the KKM sets, a forest formed by the items with several maximizing owners, together with an augmenting-tree procedure, produces an allocation in which every agent can reach a common price threshold by toggling one item; a limiting argument then yields fPO. For XEF1, the labels instead ask for a bundle of minimum price, each agent receives a private auxiliary good, the weights enter the welfare objective through reciprocals, and a different augmenting procedure is used. The two constructions select their weights and allocations separately, with no guarantee of a common witness, and there is no evident way to run them together.

\paragraph{Our approach.}
We use one family of KKM sets for both halves of IXEF1. Following \citet{CSV26}, we add to the weighted welfare a small secondary score that makes the witnesses supplied by KKM interlace, and we label weights by the divergence of a flow of weighted violations. Maximizers of the perturbed score need not be fPO, but their welfare loss tends to zero with the secondary score, so the limiting positive weights support every limiting witness and certify fPO. Our score acts on benefit lists, which combine the goods an agent owns with the chores she does not own. The key step is \Cref{lem:potential}, which works one price threshold at a time: at a threshold that no permitted deletion reaches and at which the benefit counts of the envious and the envied agent are at their lower and upper levels, respectively, interlacing supplies both a good and a chore outside the two compared bundles, and the good is tight for the envious agent, so it can be added to her bundle. Integrating over thresholds charges the rest of the envy gap to a common potential. A correction for large weight ratios makes the KKM boundary condition hold without creating a directed cycle. The proof works with the original values, including ties. \citet{LLTZ26} use the same template of KKM sets over welfare weights, perturbed maximizers, consolidation of several witnesses, and a limiting argument for weighted envy-freeness up to one transfer; what is specific to IXEF1 is the common interlacing potential that handles both of its halves.

\paragraph{Proof plan.}
\Cref{sec:signs} reduces the signs of the values. \Cref{sec:interlacing} defines benefit lists and proves that score maximizers interlace. \Cref{sec:potential} shows that interlaced supported witnesses admit a common potential that increases along every violation, and \Cref{sec:source} shows how such a potential selects a witness without violations. \Cref{sec:kkm} defines the labels, verifies the KKM conditions, and completes the proof.

\subsection{Sign reduction}\label{sec:signs}

Reductions from subjective to objective mixed manna, in which every item becomes nonnegative for all agents or negative for all agents, appear in earlier work \citep{WXZ25,LLTZ26}. The following version records that the reduction preserves positive support and every monotone repair criterion.

\begin{lemma}[Sign reduction]\label{lem:signs}
Let $F$ be a monotone repair criterion. Transform an additive instance as follows: replace the negative values of every item that some agent values positively by zero, and then remove every item that is nonpositive for every agent and zero for some agent, recording one such agent for it. In the transformed instance, every item is either nonnegative for every agent and positive for some agent, or strictly negative for every agent. If an allocation of the transformed instance satisfies $F$ and is supported by strictly positive weights $\lambda$, then assigning each removed item to its recorded agent yields an allocation of the original instance that satisfies $F$ and is supported by $\lambda$.
\end{lemma}
\begin{proof}
The claim about the transformed instance is immediate. Let $B$ be the given allocation and $A$ the resulting allocation of the original instance. An item that some agent values positively has a positive maximal weighted value, which raising negative values to zero does not change, so its owner remains a maximizer for the original values. A removed item has maximal weighted value zero, attained by its recorded agent. Hence $\lambda$ supports $A$.

Fix distinct agents $i,j$. By \Cref{lem:additive} and the monotonicity of $F$, it suffices to show that, from $B$ in the transformed instance to $A$ in the original instance, the gap $\Delta_{ij}$ weakly decreases and each correction in \Cref{eq:corrections} weakly increases: then every repair predicate that holds for $B$ also holds for $A$. We pass through the allocation $A$ evaluated with the raised values. First restore the removed items. Such an item $o$ satisfies $v_i(o)\le0$, and $v_i(o)=0$ if its recorded agent is $i$. If it is placed in $A_j$, then $\Delta_{ij}$ changes by $v_i(o)\le0$; otherwise $\Delta_{ij}$ is unchanged. A nonpositive value outside $A_i$ or inside $A_j$ does not change $\delta_i^+$ or $\delta_j^-$, a zero value in $A_i$ does not change $\delta_i^-$, and a nonpositive value outside $A_j$ can only increase $\delta_j^+$. Next lower the raised values back to the original ones. Each item of $A_i$ is a chore, a restored item, or an item that some agent values positively. The values of chores and of restored items were not changed; in particular, a restored item in $A_i$ has value zero to its recorded agent $i$ before and after lowering the raised values. For an item that some agent values positively, support at positive weights makes $v_i(o)>0$, so this value was not changed either. Hence $v_i(A_i)$ and $\delta_i^-$ are unchanged. The values of other items weakly decrease, and only negative original values change. Thus $v_i(A_j)$ weakly decreases, $\delta_i^+$ and $\delta_j^-$ are unchanged, and $\delta_j^+$ weakly increases.
\end{proof}

Henceforth $\mathcal G$ denotes the set of goods, which are nonnegative for every agent and positive for some agent, and $\mathcal C$ the set of chores, which are strictly negative for every agent. We may assume that $n\ge2$ and $m\ge1$, since otherwise \Cref{thm:main} is immediate. Set
\[
\vmax=\max_{i,o}|v_i(o)|,\qquad\vmin=\min\{|v_i(o)|:v_i(o)\ne0\},\qquad\kappa=\frac{2\vmax}{\vmin},\qquad\Gamma=\kappa^n,
\]
and fix the weight floor
\begin{equation}\label{eq:eta}
\eta=\frac{1}{4[n\Gamma+2(n-1)m\kappa]},\qquad\lambda_i=w_i+\eta\quad\text{for }w\in\Delta_{n-1}.
\end{equation}
The floor keeps every weight positive, including on the faces of the simplex, and is small enough for the boundary estimate in \Cref{lem:cover}. At positive weights, every good has a positive price and every chore has a negative price.

\subsection{Benefit lists and interlacing}\label{sec:interlacing}

For an allocation $A$ and prices $p$, the \emph{benefit list} $T_i(A,p)$ of agent $i$ is the multiset consisting of the prices $p_g$ of the goods $g\in A_i\cap\mathcal G$ together with one relief value $-p_c$ for each chore $c\in\mathcal C\setminus A_i$. Each benefit list is nonnegative and has at most $m$ entries. Let $\topk_k(T)$ be the sum of the $k$ largest entries of $T$, padded by zeros, and define the \emph{benefit score} and the perturbed objective
\[
\Phi(A,p)=\sum_{i=1}^n\sum_{k=1}^m\topk_k\bigl(T_i(A,p)\bigr),\qquad S_\mu(A,w)=\sum_i\lambda_iv_i(A_i)+\mu\,\Phi\bigl(A,p(w)\bigr),
\]
where $\mu>0$ and $p(w)$ are the prices at the weights $\lambda=w+\eta\mathbf 1$. A chore contributes relief to every agent who does not own it. The same score is used for every label, which is what makes the witnesses interlace. For $s>0$, the \emph{benefit count} of agent $i$ in $A$ is
\[
N_i^A(s)=\bigl|\{g\in A_i\cap\mathcal G:p_g\ge s\}\bigr|+\bigl|\{c\in\mathcal C\setminus A_i:-p_c\ge s\}\bigr|.
\]
A family of allocations is \emph{interlaced} if $|N_i^A(s)-N_i^B(s)|\le1$ for all allocations $A,B$ in the family, all agents $i$, and all $s>0$.

\begin{lemma}[Interlacing]\label{lem:interlace}
Fix prices $p$ with $p_g>0$ for $g\in\mathcal G$ and $p_c<0$ for $c\in\mathcal C$, a function $\psi$ that is linear in the item--agent incidences, and $\mu>0$. The complete allocations maximizing $\psi(A)+\mu\Phi(A,p)$ form an interlaced family.
\end{lemma}
\begin{proof}
Let $A,B$ be maximizers. Order the items $o_1,\ldots,o_m$ by decreasing absolute price and put $\sigma_k=\operatorname{sign}(p_{o_k})$. For an incidence vector $x$, define the signed ownership prefixes $y_{ik}=\sum_{\ell\le k}\sigma_\ell x_{io_\ell}$. At the midpoint $\frac12(x^A+x^B)$ of the two incidence vectors, impose floor and ceiling bounds on every incidence $x_{io}$ and on every prefix $y_{ik}$.

These constraints form a network-flow system. Agent $i$ has a chain whose $k$th arc carries $y_{ik}$, starting from zero. A good is a node with supply one whose assignment arcs enter the agent chains at its rank; a chore is a node with demand one whose assignment arcs leave the chains at its rank. The final chain arcs enter a common terminal with net demand $|\mathcal G|-|\mathcal C|$. Assignment arcs carry the incidence bounds and chain arcs the prefix bounds; negative lower bounds are handled by shifting. All supplies and bounds are integers, and the midpoint is feasible, so network-flow integrality \citep{Schrijver03} supplies an integral allocation $X$. Rounding all prefixes simultaneously in this way is an instance of two-way rounding \citep{Knuth95}; \citet{BCKM13} use related hierarchies of floor and ceiling constraints for random allocation.

Let $Y=x^A+x^B-x^X$ incidencewise. The incidence bounds make $X$ and $Y$ complete allocations whose incidences sum to those of $A$ and $B$, and their signed prefixes differ by at most one. For a threshold $s>0$, let $k=|\{o:|p_o|\ge s\}|$, which includes every item tied at $s$. Then the benefit count $N_i(s)$ equals the signed prefix $y_{ik}$ plus the number of chores among $o_1,\ldots,o_k$, which does not depend on the allocation. Since every prefix is rounded, $X$ and $Y$ split every benefit count of $A$ and $B$ as evenly as possible.

For a nonnegative multiset $T$ with counts $N_T(s)$, we have $\topk_k(T)=\int_0^\infty\min\{k,N_T(s)\}\,ds$. At a fixed total count, an even split maximizes the sum of the two truncated counts, so every paired top-$k$ sum weakly increases from $A,B$ to $X,Y$. If some agent and threshold have counts $a\ge b+2$, choosing $k=b+1$ gives a strict increase. Any failure of interlacing persists on a threshold interval of positive length, since all prices are nonzero, so $\Phi(X,p)+\Phi(Y,p)>\Phi(A,p)+\Phi(B,p)$. But $\psi(X)+\psi(Y)=\psi(A)+\psi(B)$, contradicting the optimality of $A$ and $B$.
\end{proof}

\subsection{A potential for all violations}\label{sec:potential}

For an allocation $A$ write $b_i=p(A_i)$. An outside good used as an addition must have the stated price for the envious agent herself, so the next certificate requires her weighted value of that good to equal its price; for the outside chore, the bound from dual feasibility suffices.

\begin{lemma}[Price certificate]\label{lem:certificate}
Let $A$ be supported by $\lambda>0$, and let $i,j$ be distinct. Define
\[
\begin{aligned}
\hat\delta_i^-&=\max\bigl(\{0\}\cup\{-p_c:c\in A_i\cap\mathcal C\}\bigr),&\qquad
\hat\delta_j^-&=\max\bigl(\{0\}\cup\{p_g:g\in A_j\cap\mathcal G\}\bigr),\\
\hat\delta_i^+&=\max\bigl(\{0\}\cup\{p_g:g\in\mathcal G\setminus(A_i\cup A_j),\ q_i(g)=p_g\}\bigr),\\
\hat\delta_j^+&=\max\bigl(\{0\}\cup\{-p_c:c\in\mathcal C\setminus(A_i\cup A_j)\}\bigr),
\end{aligned}
\]
and $\alpha_{ij}=\max\{\hat\delta_i^-,\hat\delta_j^-,\min(\hat\delta_i^+,\hat\delta_j^+)\}$. If $b_j-b_i\le\alpha_{ij}$, the pair $(i,j)$ satisfies IXEF1.
\end{lemma}
\begin{proof}
By support, $q_i(A_i)=b_i$ and $q_i(S)\le p(S)$ for every $S$. If $b_j\le b_i$, then $q_i(A_j)\le b_j\le b_i=q_i(A_i)$, and $i$ does not envy $j$. If $b_j-b_i\le\hat\delta_i^->0$, let $c$ attain $\hat\delta_i^-$; owner equality gives $q_i(A_i\setminus\{c\})=b_i-p_c\ge b_j\ge q_i(A_j)$. If $b_j-b_i\le\hat\delta_j^->0$, let $g$ attain $\hat\delta_j^-$; then $q_i(A_j\setminus\{g\})\le b_j-p_g\le b_i=q_i(A_i)$. In these cases the pair satisfies EF1 and hence IXEF1 by \Cref{eq:ixef}. In the remaining case, $b_j-b_i\le\min(\hat\delta_i^+,\hat\delta_j^+)$ and both maxima are positive; let $g$ and $c$ attain them. Then $q_i(A_i\cup\{g\})=b_i+p_g\ge b_j\ge q_i(A_j)$ and $q_i(A_j\cup\{c\})\le b_j+p_c\le b_i=q_i(A_i)$. Dividing by $\lambda_i>0$ gives $R_{e_i^+}$ and $R_{e_j^+}$, so the pair satisfies IXEF1.
\end{proof}

The next lemma is the step that uses the two outside additions together. It is the analogue for IXEF1 of the common intervals that \citet{CSV26} obtain for EF[1,1]. It works threshold by threshold: when no item in the two compared bundles supplies a permitted deletion reaching a threshold at which the benefit counts of the envious and the envied agent are at their lower and upper levels, respectively, the interlaced benefit lists supply a good and a chore outside both bundles that reach that threshold. Integration then bounds the price gap by the permitted correction plus a difference of potentials.

\begin{lemma}[Potential]\label{lem:potential}
Let $\mathcal F$ be a nonempty interlaced family of allocations supported by common positive weights. There are numbers $\beta_1,\ldots,\beta_n$ such that every IXEF1 violation of a pair $(i,j)$ in every $A\in\mathcal F$ satisfies $\beta_i<\beta_j$. Hence the union over $A\in\mathcal F$ of the directed graphs of IXEF1 violations is acyclic.
\end{lemma}
\begin{proof}
Put $\overline N_i(s)=\max_{B\in\mathcal F}N_i^B(s)$, $\underline N_i(s)=(\overline N_i(s)-1)_+$, and $\beta_i=\int_0^\infty\underline N_i(s)\,ds$, where $(z)_+=\max(z,0)$. By interlacing, the remainder $z_i^A(s)=N_i^A(s)-\underline N_i(s)$ is zero or one for every $A\in\mathcal F$. We claim that $z_i^A(s)=0$ and $z_j^A(s)=1$ imply $\alpha_{ij}(A)\ge s$.

If $A_i$ contains a chore with $-p_c\ge s$ or $A_j$ contains a good with $p_g\ge s$, then $\hat\delta_i^-\ge s$ or $\hat\delta_j^-\ge s$. Otherwise put $\mathcal G_s=\{g\in\mathcal G:p_g\ge s\}$ and $\mathcal C_s=\{c\in\mathcal C:-p_c\ge s\}$. Because $A_j$ contains no good of $\mathcal G_s$, we have $N_j^A(s)=|\mathcal C_s|-|A_j\cap\mathcal C_s|\ge z_j^A(s)=1$. Thus some chore of $\mathcal C_s$ lies outside $A_j$ and, since $A_i$ contains none, outside $A_i\cup A_j$; hence $\hat\delta_j^+\ge s$. Moreover, $N_i^A(s)=|\mathcal C_s|+|A_i\cap\mathcal G_s|\ge1$, so $z_i^A(s)=0$ implies $\overline N_i(s)=N_i^A(s)+1$. Choose $B\in\mathcal F$ attaining this maximum. Then
\[
|B_i\cap\mathcal G_s|-|A_i\cap\mathcal G_s|-|B_i\cap\mathcal C_s|=N_i^B(s)-N_i^A(s)=1.
\]
Hence $B_i$ contains a good $g\in\mathcal G_s\setminus A_i$. Common support makes $q_i(g)=p_g$, and $g\notin A_j$ because $A_j$ contains no good of $\mathcal G_s$. Thus $\hat\delta_i^+\ge s$, which proves the claim.

Since the remainders are binary, the claim gives $z_j^A(s)-z_i^A(s)\le\mathbf 1[0<s\le\alpha_{ij}(A)]$. With $\chi=\sum_{c\in\mathcal C}(-p_c)$, threshold integration gives $\int_0^\infty N_i^A(s)\,ds=b_i(A)+\chi$. Integrating the inequality between the remainders therefore yields
\begin{equation}\label{eq:potential}
b_j(A)-b_i(A)\le\beta_j-\beta_i+\alpha_{ij}(A).
\end{equation}
By \Cref{lem:certificate}, an IXEF1 violation has $b_j(A)-b_i(A)>\alpha_{ij}(A)$, so \Cref{eq:potential} implies $\beta_i<\beta_j$. No directed cycle can strictly increase a fixed potential.
\end{proof}

\subsection{Selecting a witness without violations}\label{sec:source}

The following lemma is a variant of the consolidation argument of \citet{CSV26}, which we extend by a weight correction. The correction is piecewise linear in the weights, zero on pairs whose weight ratio is at most $\Gamma\ge\kappa^n$ and linear beyond; acyclicity follows because weight ratios multiply to one around a cycle. It applies to any nonnegative violation magnitudes with a common acyclic order, and we also use it for computation.

\begin{lemma}[Source selection]\label{lem:source-selection}
Let $\lambda\in\R_{>0}^n$, $\vartheta>0$, $\kappa\ge1$, and $\Gamma\ge\kappa^n$. For each $h\in[n]$, let $E^h$ be a nonnegative $n\times n$ matrix with zero diagonal, and put
\[
K_{ij}=\vartheta(\lambda_j-\Gamma\lambda_i)_+,\qquad d_i^h=\sum_j(E_{ij}^h+K_{ij})-\sum_j(E_{ji}^h+K_{ji}).
\]
Suppose that the union of the arcs $(i,j)$ with $E_{ij}^h>0$ over all $h$ is acyclic, that every such arc satisfies $\lambda_j/\lambda_i\ge1/\kappa$, and that, for each $h\in[n]$, agent $h$ minimizes $d_i^h$ over $i\in[n]$. Then $E^h=0$ for some $h$. For rational data, such an index can be computed in polynomial time.
\end{lemma}
\begin{proof}
Add to the union the arcs $(i,j)$ with $K_{ij}>0$, that is, with $\lambda_j/\lambda_i>\Gamma$. A simple directed cycle has at most $n$ arcs, and the ratios $\lambda_j/\lambda_i$ along it multiply to one. If it contains an added arc, this product exceeds $\Gamma\kappa^{-(n-1)}\ge\kappa\ge1$, since every other arc has ratio at least $1/\kappa$. A cycle without added arcs is excluded by assumption, so the enlarged union is acyclic.

Choose a source $r$ of the enlarged union. It has no incoming flow in any matrix $E^h+K$, so $d_r^h\ge0$ for every $h$. By assumption, $r$ minimizes the divergences $d^r$, which sum to zero; hence all of them are zero. A nonnegative flow on an acyclic graph whose divergence vanishes at every vertex is zero, as one sees by repeatedly deleting a source, which has zero outgoing flow. Thus $E^r=0$. Constructing the union and finding a source take polynomial time.
\end{proof}

\subsection{Labels and the KKM argument}\label{sec:kkm}

For every allocation $A$, including unsupported ones, and weights $\lambda=w+\eta\mathbf 1$, put $u_i=\lambda_iv_i(A_i)$, $b_i=p(A_i)$, $\sigma_i=b_i-u_i$, and $\Omega=\sum_i\sigma_i$. All $\sigma_i$ are nonnegative, and $\Omega$ is the loss in weighted welfare relative to the maximum $\sum_op_o$. Let $b_{\max}=\max_ib_i$ and $b_{\min}=\min_ib_i$. Define the weighted violation magnitudes, using the corrections of \Cref{eq:corrections},
\begin{equation}\label{eq:violation}
E_{ij}=\lambda_i\Bigl(\Delta_{ij}-\max\bigl\{\delta_i^-,\delta_j^-,\min(\delta_i^+,\delta_j^+)\bigr\}\Bigr)_+\quad(i\ne j),\qquad E_{ii}=0.
\end{equation}
By \Cref{eq:ixef}, $A$ is IXEF1 if and only if all $E_{ij}$ vanish. Regard $E_{ij}$ as a flow from $i$ to $j$. We add a correction from agents of much smaller weight to agents of larger weight, and let $d_i$ be the outgoing minus the incoming flow:
\begin{equation}\label{eq:divergence}
K_{ij}=\vmax(\lambda_j-\Gamma\lambda_i)_+,\qquad d_i=\sum_j(E_{ij}+K_{ij})-\sum_j(E_{ji}+K_{ji}).
\end{equation}
Thus $\sum_id_i=0$. The labels and KKM sets are
\begin{align}
\ell_i(A,w)&=(b_{\max}-u_i)+(b_i-b_{\min})+d_i=b_{\max}-b_{\min}+\sigma_i+d_i,\label{eq:label}\\
\mathcal L_i^\mu&=\bigl\{w\in\Delta_{n-1}:\exists A\in\textstyle\argmax_ZS_\mu(Z,w)\text{ with }\ell_i(A,w)=\min_k\ell_k(A,w)\bigr\},\notag
\end{align}
where all maximizations range over complete integral allocations. The first two terms of $\ell_i$ recall the maximum-price and minimum-price labels of \citet{BV26}. At a supported allocation $u_i=b_i$, so their sum is the same for every agent, and the divergence decides which agents receive the label.

Since $\lambda_i\le1+\eta$, every price has magnitude at most $(1+\eta)\vmax$, and hence $0\le\Phi\le\Phimax:=nm^2(1+\eta)\vmax$. Throughout the KKM argument, choose
\begin{equation}\label{eq:mu}
0<\mu\Phimax<\min\{\eta\vmin/2,\ \vmax/4\}.
\end{equation}

\begin{lemma}[Closedness and welfare loss]\label{lem:closed}
Each $\mathcal L_i^\mu$ is closed, and every maximizer of $S_\mu(\cdot,w)$ satisfies $\Omega\le\mu\Phimax$.
\end{lemma}
\begin{proof}
For a fixed allocation, all prices, scores, and labels are continuous in $w$. The conditions that $A$ maximizes $S_\mu$ and that $i$ minimizes the label are finitely many closed inequalities, and $\mathcal L_i^\mu$ is the union of the resulting closed sets over finitely many allocations; this is the finite-allocation argument of \citet{BV26}. A weighted-welfare maximizer has welfare $\sum_op_o$ and score at least zero, so comparing it with a maximizer of $S_\mu$ gives $\Omega\le\mu\Phi\le\mu\Phimax$.
\end{proof}

To prove the boundary condition, we bound the incoming violations of an agent on a face of the simplex and show that her outgoing correction is larger.

\begin{lemma}[Weight domination]\label{lem:domination}
If $\lambda_i>\kappa\lambda_j$ and $\Omega<\eta\vmin/2$, then agent $i$ does not envy agent $j$.
\end{lemma}
\begin{proof}
Every item contributes a nonnegative loss $p_o-q_k(o)$ to $\Omega$, where $k$ owns $o$. If $j$ owns an item $o$ with $v_i(o)>0$, its loss is at least $\lambda_iv_i(o)-\lambda_jv_j(o)\ge\lambda_i\vmin-\lambda_j\vmax>\lambda_i\vmin/2\ge\eta\vmin/2$, a contradiction. If $i$ owns a chore $c$, its loss is at least $\lambda_jv_j(c)-\lambda_iv_i(c)\ge\lambda_i\vmin-\lambda_j\vmax$, the same bound. Thus $i$ owns only goods, and every item of $A_j$ has value at most zero to $i$; hence $v_i(A_i)\ge0\ge v_i(A_j)$.
\end{proof}

\begin{lemma}[Face covering]\label{lem:cover}
For every $w\in\Delta_{n-1}$, every agent with a minimum label in any maximizer of $S_\mu(\cdot,w)$ belongs to $\supp(w)$.
\end{lemma}
\begin{proof}
Only proper faces require proof. For an agent $k\notin\supp(w)$ we have $\lambda_k=\eta\le\lambda_j$ for every $j$, so no correction $K_{jk}$ is positive, while the outgoing correction is
\[
\vmax\sum_j(\lambda_j-\Gamma\eta)_+\ge\vmax\Bigl(\sum_j\lambda_j-n\Gamma\eta\Bigr)\ge\vmax(1-n\Gamma\eta).
\]
By \Cref{lem:closed,lem:domination} and \Cref{eq:mu}, an incoming violation from $j$ to $k$ requires $\lambda_j\le\kappa\eta$, and its magnitude is at most $\lambda_j\Delta_{jk}\le2m\vmax\lambda_j\le2m\vmax\kappa\eta$. Consequently, using \Cref{eq:eta},
\[
d_k\ge\vmax\bigl[1-n\Gamma\eta-2(n-1)m\kappa\eta\bigr]=\tfrac34\vmax.
\]
Since $\sum_id_i=0$ and every agent outside $\supp(w)$ has positive divergence, some agent $h\in\supp(w)$ has $d_h\le0$. Also $\sigma_h\le\Omega<\vmax/4$. Thus $\ell_h<b_{\max}-b_{\min}+\vmax/4$, whereas every label of an agent outside $\supp(w)$ is at least $b_{\max}-b_{\min}+\frac34\vmax$.
\end{proof}

\begin{lemma}[Common KKM point]\label{lem:kkm}
For every $\mu$ satisfying \Cref{eq:mu}, $\bigcap_i\mathcal L_i^\mu\ne\varnothing$.
\end{lemma}
\begin{proof}
Every $w$ has a maximizer of $S_\mu(\cdot,w)$ and an agent with a minimum label in it. By \Cref{lem:closed,lem:cover}, the sets $\mathcal L_i^\mu$ are closed and every $w$ belongs to $\mathcal L_i^\mu$ for some $i\in\supp(w)$. \Cref{lem:kkm-standard} gives a common point.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Work in the transformed instance of \Cref{lem:signs}. Keep $\eta$ fixed and let $\mu\to0$ through values satisfying \Cref{eq:mu}. By \Cref{lem:kkm}, choose $w^\mu\in\bigcap_i\mathcal L_i^\mu$ and, for each agent $i$, a maximizer $A^{i,\mu}$ of $S_\mu(\cdot,w^\mu)$ in which $i$ has a minimum label. By compactness of the simplex and finiteness of the set of allocations, some sequence has $w^\mu\to w^*$ and constant witnesses $A^i$. Put $\lambda_i^*=w_i^*+\eta>0$.

By \Cref{lem:closed}, the welfare loss of every witness tends to zero, so all witnesses $A^i$ are supported by $\lambda^*$. By \Cref{lem:interlace}, applied with $\psi(A)=\sum_i\lambda_iv_i(A_i)$, the witnesses form an interlaced family before the limit, and they remain interlaced at the limit. Indeed, pad each benefit list with zeros to length $m$ and let $t_{ik}^A$ be its $k$th largest entry; interlacing is equivalent to $t_{i,k+1}^A\le t_{ik}^B$ for all witnesses $A,B$, agents $i$, and $1\le k<m$, and these inequalities are closed because order statistics are continuous in the prices. The label inequalities also persist, and since $\sigma_i=0$ at a supported allocation, \Cref{eq:label} shows that agent $i$ minimizes $d_i$ in $A^i$.

Let $\mathcal F=\{A^1,\ldots,A^n\}$. The union of its graphs of IXEF1 violations is acyclic by \Cref{lem:potential}. By \Cref{lem:domination}, applied with $\Omega=0$, every violation of a pair $(i,j)$ satisfies $\lambda_j^*/\lambda_i^*\ge1/\kappa$. Apply \Cref{lem:source-selection} with $\vartheta=\vmax$ to the matrices $E(A^1),\ldots,E(A^n)$ of \Cref{eq:violation}. It supplies an index $r$ with $E(A^r)=0$, so $A^r$ is IXEF1, and it is supported by $\lambda^*>0$. Finally, \Cref{lem:signs} returns an allocation of the original instance that is IXEF1 and supported by $\lambda^*$, hence fPO by \Cref{prop:positive-support}. By \Cref{prop:equivalence}, it is IEF1 and XEF1.
\end{proof}

\section{The frontier of monotone repair criteria}\label{sec:frontier}

\Cref{thm:main} and the existence of EF[1,1] and fPO allocations \citep{CSV26} give two incomparable guarantees compatible with fPO. This section shows that together they determine exactly which monotone repair criteria are compatible with fPO, explains why this frontier, unlike its counterparts for goods, for chores, without efficiency requirements, and under effective bundle-size bounds, has two maximal elements, and treats ordinary Pareto optimality and nonadditive valuations.

\subsection{Repair profiles}\label{sec:profiles}

Recall from \Cref{sec:repair} that the repair profile $\rho_{ij}(A)$ of a comparison is the upward-closed set of budgets that repair it, and that a monotone repair criterion accepts every superset of a profile that it accepts. For additive valuations, \Cref{lem:additive} gives $\rho_{ij}(A)=\{\vec e:\vec e\cdot\vec\delta\ge\Delta_{ij}\}$. For a class $\mathcal J$ of instances, let $\mathcal P(\mathcal J)$ be the set of profiles of all comparisons in all allocations of instances in $\mathcal J$. For monotone repair criteria $F,F'$, we write $F\Rightarrow F'$ on $\mathcal J$ if every profile in $\mathcal P(\mathcal J)$ accepted by $F$ is accepted by $F'$, and $F\Leftrightarrow F'$ if both implications hold. Without qualification, $\mathcal J$ is the class of all additive mixed-manna instances. Equivalent criteria are interchangeable, so the classification below is up to equivalence.

\begin{definition}[Attainability and compatibility]\label{def:compatible}
A monotone repair criterion $F$ is \emph{attainable} on a class $\mathcal J$ of instances if every instance in $\mathcal J$ admits a complete allocation satisfying $F$. It is \emph{compatible with PO} (respectively, \emph{with fPO}) on $\mathcal J$ if every instance in $\mathcal J$ admits a complete allocation that satisfies $F$ and is PO (respectively, fPO). Given common bounds on bundle sizes, $F$ is \emph{compatible with fPO within the bounds} on $\mathcal J$ if every instance in $\mathcal J$ admits a complete allocation that obeys the bounds, satisfies $F$, and is fPO within the bounds.
\end{definition}

Five profiles suffice for the classification. Each is realized by a comparison in which agent $i$ has the indicated values for the items in $A_i$, in $A_j$, and in the bundles of other agents.
\begin{itemize}
\item $\rhog=\{\vec e:e_i^+=1\text{ or }e_j^-=1\}$: one good worth $1$ in $A_j$ and nothing else (\Cref{ex:one-good}); here $\vec\delta=(1,0,0,1)$ and $\Delta_{ij}=1$.
\item $\rhoc=\{\vec e:e_i^-=1\text{ or }e_j^+=1\}$: one chore worth $-1$ in $A_i$ and nothing else; here $\vec\delta=(0,1,1,0)$ and $\Delta_{ij}=1$.
\item $\rhox=\{\vec e:e_i^+=1\text{ or }e_j^+=1\}$: two chores worth $-1$ each in $A_i$, an empty $A_j$, and a good worth $2$ and a chore worth $-2$ held by a third agent; here $\vec\delta=(2,1,2,0)$ and $\Delta_{ij}=2$.
\item $\rhop$, the set of budgets with at least two coordinates equal to one, except $e_i^-e_j^+$: a chore worth $-1$ in $A_i$ and a good worth $2$ in $A_j$; here $\vec\delta=(2,1,1,2)$ and $\Delta_{ij}=3$.
\item $\rhom$, the set of budgets with at least two coordinates equal to one, except $e_i^+e_j^-$: a chore worth $-2$ in $A_i$ and a good worth $1$ in $A_j$; here $\vec\delta=(1,2,2,1)$ and $\Delta_{ij}=3$.
\end{itemize}
Each profile follows from \Cref{lem:additive}. \Cref{fig:cubes} draws $\rhox$ and $\rhop$, and \Cref{tab:profiles} records which of EF1, EF[1,1], and IXEF1 accept each profile; each entry is a direct check of the defining formulas.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  acc/.style={draw=ForestGreen!70!black,fill=ForestGreen!18,rounded corners=2pt,inner sep=1.4pt,font=\scriptsize,minimum height=4mm},
  rej/.style={draw=black!35,fill=white,rounded corners=2pt,inner sep=1.4pt,font=\scriptsize,text=black!60,minimum height=4mm},
  spec/.style={draw=BrickRed,very thick},
  edge/.style={draw=black!25,thin}]
\begin{scope}[xshift=-4.05cm]
\node[rej] (A0000) at (0.0,0) {$\varnothing$};
\node[acc] (A1000) at (-1.638,1.05) {$i^+$};
\node[rej] (A0100) at (-0.546,1.05) {$i^-$};
\node[acc] (A0010) at (0.546,1.05) {$j^+$};
\node[rej] (A0001) at (1.638,1.05) {$j^-$};
\node[acc] (A1100) at (-2.604,2.1) {$i^+i^-$};
\node[acc] (A1010) at (-1.562,2.1) {$i^+j^+$};
\node[acc] (A1001) at (-0.521,2.1) {$i^+j^-$};
\node[acc] (A0110) at (0.521,2.1) {$i^-j^+$};
\node[rej,spec] (A0101) at (1.562,2.1) {$i^-j^-$};
\node[acc] (A0011) at (2.604,2.1) {$j^+j^-$};
\node[acc] (A1110) at (-1.848,3.15) {$i^+i^-j^+$};
\node[acc] (A1101) at (-0.613,3.15) {$i^+i^-j^-$};
\node[acc] (A1011) at (0.613,3.15) {$i^+j^+j^-$};
\node[acc] (A0111) at (1.848,3.15) {$i^-j^+j^-$};
\node[acc] (A1111) at (0.0,4.2) {$\text{all}$};
\draw[edge] (A0000) -- (A1000);
\draw[edge] (A0000) -- (A0100);
\draw[edge] (A0000) -- (A0010);
\draw[edge] (A0000) -- (A0001);
\draw[edge] (A1000) -- (A1100);
\draw[edge] (A1000) -- (A1010);
\draw[edge] (A1000) -- (A1001);
\draw[edge] (A0100) -- (A1100);
\draw[edge] (A0100) -- (A0110);
\draw[edge] (A0100) -- (A0101);
\draw[edge] (A0010) -- (A1010);
\draw[edge] (A0010) -- (A0110);
\draw[edge] (A0010) -- (A0011);
\draw[edge] (A0001) -- (A1001);
\draw[edge] (A0001) -- (A0101);
\draw[edge] (A0001) -- (A0011);
\draw[edge] (A1100) -- (A1110);
\draw[edge] (A1100) -- (A1101);
\draw[edge] (A1010) -- (A1110);
\draw[edge] (A1010) -- (A1011);
\draw[edge] (A1001) -- (A1101);
\draw[edge] (A1001) -- (A1011);
\draw[edge] (A0110) -- (A1110);
\draw[edge] (A0110) -- (A0111);
\draw[edge] (A0101) -- (A1101);
\draw[edge] (A0101) -- (A0111);
\draw[edge] (A0011) -- (A1011);
\draw[edge] (A0011) -- (A0111);
\draw[edge] (A1110) -- (A1111);
\draw[edge] (A1101) -- (A1111);
\draw[edge] (A1011) -- (A1111);
\draw[edge] (A0111) -- (A1111);
\node[font=\small,anchor=north] at (0,-0.45) {(a) the profile $\rhox$};
\end{scope}
\begin{scope}[xshift=4.05cm]
\node[rej] (B0000) at (0.0,0) {$\varnothing$};
\node[rej] (B1000) at (-1.638,1.05) {$i^+$};
\node[rej] (B0100) at (-0.546,1.05) {$i^-$};
\node[rej] (B0010) at (0.546,1.05) {$j^+$};
\node[rej] (B0001) at (1.638,1.05) {$j^-$};
\node[acc] (B1100) at (-2.604,2.1) {$i^+i^-$};
\node[acc] (B1010) at (-1.562,2.1) {$i^+j^+$};
\node[acc] (B1001) at (-0.521,2.1) {$i^+j^-$};
\node[rej,spec] (B0110) at (0.521,2.1) {$i^-j^+$};
\node[acc] (B0101) at (1.562,2.1) {$i^-j^-$};
\node[acc] (B0011) at (2.604,2.1) {$j^+j^-$};
\node[acc] (B1110) at (-1.848,3.15) {$i^+i^-j^+$};
\node[acc] (B1101) at (-0.613,3.15) {$i^+i^-j^-$};
\node[acc] (B1011) at (0.613,3.15) {$i^+j^+j^-$};
\node[acc] (B0111) at (1.848,3.15) {$i^-j^+j^-$};
\node[acc] (B1111) at (0.0,4.2) {$\text{all}$};
\draw[edge] (B0000) -- (B1000);
\draw[edge] (B0000) -- (B0100);
\draw[edge] (B0000) -- (B0010);
\draw[edge] (B0000) -- (B0001);
\draw[edge] (B1000) -- (B1100);
\draw[edge] (B1000) -- (B1010);
\draw[edge] (B1000) -- (B1001);
\draw[edge] (B0100) -- (B1100);
\draw[edge] (B0100) -- (B0110);
\draw[edge] (B0100) -- (B0101);
\draw[edge] (B0010) -- (B1010);
\draw[edge] (B0010) -- (B0110);
\draw[edge] (B0010) -- (B0011);
\draw[edge] (B0001) -- (B1001);
\draw[edge] (B0001) -- (B0101);
\draw[edge] (B0001) -- (B0011);
\draw[edge] (B1100) -- (B1110);
\draw[edge] (B1100) -- (B1101);
\draw[edge] (B1010) -- (B1110);
\draw[edge] (B1010) -- (B1011);
\draw[edge] (B1001) -- (B1101);
\draw[edge] (B1001) -- (B1011);
\draw[edge] (B0110) -- (B1110);
\draw[edge] (B0110) -- (B0111);
\draw[edge] (B0101) -- (B1101);
\draw[edge] (B0101) -- (B0111);
\draw[edge] (B0011) -- (B1011);
\draw[edge] (B0011) -- (B0111);
\draw[edge] (B1110) -- (B1111);
\draw[edge] (B1101) -- (B1111);
\draw[edge] (B1011) -- (B1111);
\draw[edge] (B0111) -- (B1111);
\node[font=\small,anchor=north] at (0,-0.45) {(b) the profile $\rhop$};
\end{scope}
\end{tikzpicture}
\caption{Two repair profiles drawn in the Boolean lattice of repair budgets. Each budget is named by its coordinates equal to one, with $i^+$ short for $e_i^+$ and so on, and shaded budgets repair the envy; every profile is upward closed. (a) The profile $\rhox$ contains $e_i^+$ and $e_j^+$, as IXEF1 requires when EF1 fails, but not $e_i^-e_j^-$ (outlined in red), so it violates EF[1,1]. (b) The profile $\rhop$ contains every budget with two coordinates except $e_i^-e_j^+$ (outlined in red), so it satisfies EF[1,1] but violates EF1, IXEF1, and $\Thp$. Whether a criterion accepts $\rhox$ splits the monotone relaxations of EF1 (\Cref{lem:splitting}).}
\label{fig:cubes}
\end{figure}

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\toprule
Profile & EF1 & EF[1,1] & IXEF1\\
\midrule
$\rhog$ & yes & yes & yes\\
$\rhoc$ & yes & yes & yes\\
$\rhox$ & no & no & yes\\
$\rhop$ & no & yes & no\\
$\rhom$ & no & yes & no\\
\bottomrule
\end{tabular}
\caption{The five distinguished profiles and the criteria that accept them.}
\label{tab:profiles}
\end{table}

\begin{lemma}\label{lem:ef1-profiles}
The profile of every comparison satisfying EF1 contains $\rhog$ or $\rhoc$. Consequently, $\EFone\Rightarrow F$ if and only if $F$ accepts both $\rhog$ and $\rhoc$.
\end{lemma}
\begin{proof}
If $R_{e_j^-}$ holds, then $\Delta_{ij}\le\delta_j^-\le\delta_i^+$ by \Cref{lem:additive}, so every budget with $e_i^+=1$ or $e_j^-=1$ repairs the comparison, and its profile contains $\rhog$. If $R_{e_i^-}$ holds, then $\Delta_{ij}\le\delta_i^-\le\delta_j^+$ and the profile contains $\rhoc$. Both $\rhog$ and $\rhoc$ satisfy EF1, so $\EFone\Rightarrow F$ requires $F$ to accept them; conversely, if $F$ accepts both, monotonicity makes $F$ accept every EF1 profile.
\end{proof}

\begin{lemma}[A splitting profile]\label{lem:splitting}
For every monotone repair criterion $F$ with $\EFone\Rightarrow F$, exactly one of $\IXEF\Rightarrow F$ and $F\Rightarrow\EFmixed$ holds, according to whether $F$ accepts $\rhox$.
\end{lemma}
\begin{proof}
Suppose that $F$ accepts $\rhox$, and consider a comparison satisfying IXEF1. Either it satisfies EF1, and $F$ accepts it, or it satisfies $R_{e_i^+}$ and $R_{e_j^+}$, so that its profile contains $\rhox$ and $F$ accepts it by monotonicity. Hence $\IXEF\Rightarrow F$. Suppose instead that $F$ rejects $\rhox$, and consider a comparison violating EF[1,1]. Every budget in its profile has $e_i^+=1$ or $e_j^+=1$, since otherwise upward closure would put $e_i^-e_j^-$ in the profile. Thus the profile is contained in $\rhox$, and $F$ rejects it by monotonicity. Hence $F\Rightarrow\EFmixed$. Both alternatives cannot hold, because $\rhox$ satisfies IXEF1 and violates EF[1,1].
\end{proof}

\begin{lemma}\label{lem:efmixed-profiles}
The profile of every comparison satisfying EF[1,1] contains $\rhop$ or $\rhom$.
\end{lemma}
\begin{proof}
Let $\Delta_{ij}\le\delta_i^-+\delta_j^-$. By \Cref{lem:additive}, $\delta_i^+\ge\delta_j^-$ and $\delta_j^+\ge\delta_i^-$, so the budgets $e_i^+e_i^-$, $e_i^+e_j^+$, $e_i^-e_j^-$, and $e_j^+e_j^-$ repair the comparison. Moreover, $(\delta_i^++\delta_j^-)+(\delta_i^-+\delta_j^+)\ge2(\delta_i^-+\delta_j^-)\ge2\Delta_{ij}$, so at least one of $e_i^+e_j^-$ and $e_i^-e_j^+$ repairs it. By upward closure, the profile contains every budget with at least two coordinates equal to one, except possibly one of these two budgets, so it contains $\rhop$ or $\rhom$.
\end{proof}

The three preceding lemmas reduce the two implications in \Cref{thm:frontier} to five checks.

\begin{lemma}[Five-profile test]\label{lem:five-profiles}
For every monotone repair criterion $F$, $\IXEF\Rightarrow F$ if and only if $F$ accepts $\rhog$, $\rhoc$, and $\rhox$, and $\EFmixed\Rightarrow F$ if and only if $F$ accepts $\rhop$ and $\rhom$.
\end{lemma}
\begin{proof}
All five profiles arise from comparisons in additive instances, and by \Cref{tab:profiles}, IXEF1 accepts the first three and EF[1,1] accepts the last two; this gives both forward implications. Conversely, if $F$ accepts $\rhog$ and $\rhoc$, then $\EFone\Rightarrow F$ by \Cref{lem:ef1-profiles}, and if $F$ also accepts $\rhox$, then $\IXEF\Rightarrow F$ by \Cref{lem:splitting}. If $F$ accepts $\rhop$ and $\rhom$, then $\EFmixed\Rightarrow F$ by \Cref{lem:efmixed-profiles} and monotonicity.
\end{proof}

By \Cref{lem:five-profiles}, the first statement of \Cref{thm:frontier} says that a monotone repair criterion is compatible with fPO exactly when it accepts all of $\rhog,\rhoc,\rhox$ or both of $\rhop,\rhom$.

The following instances force the profiles $\rhop$ and $\rhom$ under fractional efficiency. For $n\ge3$ and $m\ge4$, let $\mathcal I^+_{n,m}$ have $n$ agents, items $g,c,s,t$, and $m-4$ further items of value zero to every agent; agent~$1$ values $(g,c,s,t)$ at $(10,-3,1,1)$, and every other agent values them at $(15,-4,1,1)$. Let $\mathcal I^-_{n,m}$ be defined in the same way with the values $(5,-12,1,1)$ for agent~$1$ and $(8,-16,1,1)$ for every other agent. We write $\mathcal I^+=\mathcal I^+_{3,4}$ and $\mathcal I^-=\mathcal I^-_{3,4}$. These instances follow the pattern of the mixed-manna counterexample of \citet{MS26}: fractional efficiency together with fairness keeps the large good $g$ and the large chore $c$ apart, and the magnitudes are chosen so that the resulting comparison has a prescribed profile.

\begin{lemma}\label{lem:obstructions}
Let $n\ge3$ and $m\ge4$. Every EF[1,1] and fPO allocation of $\mathcal I^+_{n,m}$ contains a comparison whose profile is contained in $\rhop$, and every EF[1,1] and fPO allocation of $\mathcal I^-_{n,m}$ contains a comparison whose profile is contained in $\rhom$.
\end{lemma}
\begin{proof}
Fix an EF[1,1] and fPO allocation $A$ and strictly positive supporting weights $\lambda$ (\Cref{prop:positive-support}). For each agent $k$, write $G_k=v_k(g)$ and $C_k=-v_k(c)$. Agents $2,\ldots,n$ have identical values, and in both instances $G_1/G_2<C_1/C_2$, since $10/15<3/4$ and $5/8<12/16$.

First, $g$ and $c$ have different owners. If agent~$1$ owned both, support would require $\lambda_1G_1\ge\lambda_2G_2$ for $g$ and $\lambda_1C_1\le\lambda_2C_2$ for $c$, so $G_2/G_1\le\lambda_1/\lambda_2\le C_2/C_1$, which contradicts $G_1/G_2<C_1/C_2$. If an agent $r\ge2$ owned both, support for $g$ and for $c$ would give $\lambda_r\ge\lambda_k$ and $\lambda_r\le\lambda_k$ for every $k\ge2$, so agents $2,\ldots,n$ would share a common weight $\mu$, and support for $c$ would give $\lambda_1\ge(C_2/C_1)\mu>\mu$. Then $s$ and $t$ have the unique maximizing owner~$1$. Since $n\ge3$, some agent $k\notin\{1,r\}$ owns only items of value zero; she values agent~$1$'s bundle at $2$, has no chore to delete, and still values that bundle at $1>0$ after one deletion from it. This violates EF[1,1].

Hence some agent $i$ owns $c$ and a different agent $j$ owns $g$. Write $G=G_i$ and $C=C_i$. Agent $i$'s bundle consists of $c$, possibly $s$ and $t$, and items of value zero, so $v_i(A_i)\le2-C$, while $v_i(A_j)\ge G$. Thus $\Delta_{ij}\ge G+C-2$. The good $g$ has the largest value for $i$ among all items and lies in $A_j$, outside $A_i$, and $c$ is the only item of negative value and lies in $A_i$, outside $A_j$, so $\vec\delta=(G,C,C,G)$. In $\mathcal I^+$, $(G,C)\in\{(10,3),(15,4)\}$, and $G+C-2$ exceeds both $\max\{G,C\}=G$ and $2C$. By \Cref{lem:additive}, no budget with at most one coordinate equal to one repairs the comparison, and neither does $e_i^-e_j^+$, whose correction is $2C$, so the profile is contained in $\rhop$. In $\mathcal I^-$, $(G,C)\in\{(5,12),(8,16)\}$, and $G+C-2$ exceeds both $\max\{G,C\}=C$ and $2G$, so no budget with at most one coordinate equal to one repairs the comparison, nor does $e_i^+e_j^-$, whose correction is $2G$; the profile is contained in $\rhom$.
\end{proof}

Effective bounds force the same two profiles through a simpler mechanism: a mass-one mixture of a large good and a large chore can be exchanged for a single item without violating any bound.

\begin{lemma}\label{lem:bound-obstructions}
Let $n\ge2$ and $m\ge1$, and let integers $\underline s\le\lfloor m/n\rfloor$ and $\overline s\ge\lceil m/n\rceil$ exclude some allocation of $m$ items to $n$ agents. There are two additive instances with $n$ agents and $m$ items such that every allocation that obeys the bounds and is fPO within them has a comparison whose profile is contained in $\rhop$ in the first instance and in $\rhom$ in the second.
\end{lemma}
\begin{proof}
Write $\ell=\max(0,\underline s)$, $u=\min(m,\overline s)$, and $\sigma=\min\{u,m-(n-1)\ell\}$. Every allocation obeying the bounds gives each bundle at most $\sigma$ items, since the other $n-1$ bundles have at least $\ell$ items each. If $\sigma=m$, then $u=m$ and $\ell=0$, and every allocation obeys the bounds; hence $\sigma<m$, so $m\ge2$. Moreover, $\sigma\ge1$, since $u\ge\lceil m/n\rceil\ge1$ and $m-(n-1)\ell\ge m-(n-1)\lfloor m/n\rfloor\ge\lceil m/n\rceil$.

Put $T=10m$, fix $(a,b)\in\{(2,1),(1,2)\}$, and distinguish agent~$1$. The instance has a good $g$, a chore $c$, $\sigma-1$ positive fillers, and $m-\sigma-1$ negative fillers. Agent~$1$ values $g$ at $aT+1$, $c$ at $-bT$, each positive filler at $2$, and each negative filler at $-2$. Every other agent values $g$ at $aT$, $c$ at $-bT$, and every filler at $0$. The fractional bundle $Q$ consisting of a $b/(a+b)$ fraction of $g$ and an $a/(a+b)$ fraction of $c$ has mass one, value zero to every agent other than agent~$1$, and value $b/(a+b)\in(0,1)$ to agent~$1$.

We first show that every allocation obeying the bounds that gives $g$ and $c$ to a common owner admits a Pareto improvement by a fractional allocation in which every agent receives a total mass in $[\ell,u]$. In each case below, every agent other than agent~$1$ values each moved bundle, $Q$ or a filler, at zero, and agent~$1$ strictly gains. The first two exchanges preserve every agent's mass; the third moves one unit of mass to agent~$1$, who is below the upper bound, from an agent above the lower bound.
\begin{itemize}
\item If agent~$1$ owns $g$ and $c$, she owns at most $\sigma-2$ fillers, so another agent owns a positive filler. That agent gives the filler to agent~$1$ in exchange for $Q$; agent~$1$ gains $2-b/(a+b)>0$.
\item If an agent $r\ne1$ owns $g$ and $c$ and agent~$1$ owns a negative filler, agent~$1$ gives that filler to $r$ in exchange for $Q$ and gains $2+b/(a+b)$.
\item Otherwise $r\ne1$ owns $g$ and $c$ and agent~$1$ owns only positive fillers, so $|A_1|\le\sigma-1$. Then agent~$1$ can receive one more unit of mass, since $\sigma\le u$. Moreover, $|A_1|<m-(n-1)\ell$, so the other agents own more than $(n-1)\ell$ items in total, and some agent other than agent~$1$ owns at least $\ell+1$ items. If $r$ does, $r$ gives $Q$ to agent~$1$. Otherwise some agent $r'\notin\{1,r\}$ owns at least $\ell+1$ items, all of them fillers; $r'$ gives one filler to $r$, and $r$ gives $Q$ to agent~$1$. In both cases agent~$1$ gains $b/(a+b)$, and every mass stays in $[\ell,u]$.
\end{itemize}
Hence every allocation that obeys the bounds and is fPO within them gives $c$ to some agent $i$ and $g$ to a different agent $j$. Consider the comparison $(i,j)$. If $i\ne1$, all fillers have value zero to $i$, so $\Delta_{ij}\ge(a+b)T$. If $i=1$, the fillers in $A_1\cup A_j$ change $\Delta_{1j}$ by at most $2(m-2)$, so $\Delta_{1j}\ge(a+b)T-2(m-2)$. In both cases $\Delta_{ij}\ge3T-2(m-2)>2T+2$. Every correction is at most $2T+1$: the largest good available for addition or deletion is $g$, worth at most $aT+1$ to $i$, and the largest chore is $c$, of magnitude $bT$, while fillers have magnitude at most $2$. By \Cref{lem:additive}, no budget with at most one coordinate equal to one repairs the comparison. For $(a,b)=(2,1)$, the budget $e_i^-e_j^+$ has correction $\delta_i^-+\delta_j^+=2T$, so the profile is contained in $\rhop$. For $(a,b)=(1,2)$, the budget $e_i^+e_j^-$ has correction $\delta_i^++\delta_j^-\le2T+2$, so the profile is contained in $\rhom$.
\end{proof}

\subsection{The fPO frontier}\label{sec:fpo-frontier}

We can now prove the characterization.

\frontiermain*

\begin{proof}[Proof of \Cref{thm:frontier}]
If $\IXEF\Rightarrow F$, then \Cref{thm:main} gives an allocation satisfying $F$ that is fPO. If $\EFmixed\Rightarrow F$, the same follows from the EF[1,1] and fPO existence theorem of \citet{CSV26}.

Conversely, let $F$ be compatible with fPO. In the instance of \Cref{ex:one-good}, every allocation has a comparison with profile $\rhog$, and in the instance with two agents and one chore worth $-1$ to both, every allocation has a comparison with profile $\rhoc$. Hence $F$ accepts both profiles, and $\EFone\Rightarrow F$ by \Cref{lem:ef1-profiles}. If $F$ accepts $\rhox$, then $\IXEF\Rightarrow F$ by \Cref{lem:five-profiles}. Otherwise, \Cref{lem:splitting} gives $F\Rightarrow\EFmixed$, so the fPO allocations of $\mathcal I^+$ and $\mathcal I^-$ that satisfy $F$ also satisfy EF[1,1]. By \Cref{lem:obstructions}, they have comparisons whose profiles are contained in $\rhop$ and in $\rhom$, respectively, and $F$ accepts these profiles. By monotonicity, $F$ accepts $\rhop$ and $\rhom$, and $\EFmixed\Rightarrow F$ by \Cref{lem:five-profiles}.

For the second statement, let the common bounds be effective. If $\EFmixed\Rightarrow F$, then for all $n$ and $m$, the common-bounds theorem \citep{CSV26add} gives an allocation that obeys the bounds, is EF[1,1], and is fPO within the bounds, so $F$ is compatible with fPO within the bounds. Conversely, let $F$ be compatible with fPO within the bounds, and fix $n$ and $m$ for which the bounds exclude some allocation. In each of the two instances of \Cref{lem:bound-obstructions}, an allocation that obeys the bounds, satisfies $F$, and is fPO within the bounds has a comparison whose profile is contained in $\rhop$, respectively in $\rhom$, and $F$ accepts this profile. By monotonicity, $F$ accepts $\rhop$ and $\rhom$, and $\EFmixed\Rightarrow F$ by \Cref{lem:five-profiles}.
\end{proof}

\paragraph{The weakest incompatible criteria.}
Without bundle-size constraints, the four criteria
\begin{gather*}
\Thg=R_{e_i^+e_j^-},\qquad\Thc=R_{e_i^-e_j^+},\\
\Thp=\EFmixed\land\bigl(R_{e_i^+}\lor R_{e_i^-e_j^+}\bigr),\qquad\Thm=\EFmixed\land\bigl(R_{e_j^+}\lor R_{e_i^+e_j^-}\bigr)
\end{gather*}
are incompatible with fPO, and every monotone repair criterion incompatible with fPO implies at least one of them. The criterion $\Thg$ permits adding a good to $i$'s bundle and deleting a good from $j$'s bundle; $\Thc$ permits deleting a chore from $i$'s bundle and adding a chore to $j$'s bundle. For goods alone, $\Thg$ coincides with the criterion $\mathrm{EF}^1_1$ of \citet{BK19} under the convention, explicit in \citet{AFSV24}, that comparisons with an empty target bundle hold automatically; for chores alone, $\Thc$ is the ``one bad more-and-less'' criterion of \citet{FSV20}. \Cref{tab:thetas} records which of the five distinguished profiles they accept. In \Cref{ex:one-good}, every allocation has a comparison with profile $\rhog$, which $\Thc$ rejects, and with a single chore, every allocation has a comparison with profile $\rhoc$, which $\Thg$ rejects; these two criteria therefore fail even without an efficiency requirement. Since $\Thp\Rightarrow\EFmixed$ and $\Thp$ rejects $\rhop$, and hence every subset of $\rhop$, \Cref{lem:obstructions} shows that no allocation of $\mathcal I^+$ satisfies $\Thp$ and is fPO; symmetrically, no allocation of $\mathcal I^-$ satisfies $\Thm$ and is fPO. Conversely, let $F$ be incompatible with fPO. If $F$ rejects $\rhog$, every profile that $F$ accepts contains a budget with $e_i^+=e_j^-=0$ and hence, by upward closure, $e_i^-e_j^+$, so $F\Rightarrow\Thc$; symmetrically, if $F$ rejects $\rhoc$, then $F\Rightarrow\Thg$. Otherwise, $\EFone\Rightarrow F$ by \Cref{lem:ef1-profiles}, and since IXEF1 does not imply $F$, \Cref{lem:splitting} gives $F\Rightarrow\EFmixed$; since EF[1,1] does not imply $F$, \Cref{lem:five-profiles} shows that $F$ rejects $\rhop$ or $\rhom$. If $F$ rejects $\rhop$, every profile that $F$ accepts contains the zero budget, a budget with one coordinate equal to one, or $e_i^-e_j^+$. By upward closure, $R_{e_i^-}$ and $R_{e_j^+}$ each imply $R_{e_i^-e_j^+}$, and by \Cref{lem:additive}, $R_{e_j^-}$ implies $R_{e_i^+}$; hence $F\Rightarrow\Thp$. Symmetrically, if $F$ rejects $\rhom$, then $F\Rightarrow\Thm$. \Cref{tab:profiles,tab:thetas} also show that the four criteria are pairwise incomparable, that $\EFone\Rightarrow\Thp\Rightarrow\EFmixed$ and $\EFone\Rightarrow\Thm\Rightarrow\EFmixed$ with all four implications strict, and that neither $\Thg$ nor $\Thc$ is implied by EF1.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcccc@{}}
\toprule
Profile & $\Thg$ & $\Thc$ & $\Thp$ & $\Thm$\\
\midrule
$\rhog$ & yes & no & yes & yes\\
$\rhoc$ & no & yes & yes & yes\\
$\rhox$ & yes & yes & no & no\\
$\rhop$ & yes & no & no & yes\\
$\rhom$ & no & yes & yes & no\\
\bottomrule
\end{tabular}
\caption{The five distinguished profiles and the four weakest incompatible criteria that accept them.}
\label{tab:thetas}
\end{table}

\subsection{Goods, chores, and attainability}\label{sec:grid}

Without bundle-size constraints, the frontier of \Cref{thm:frontier} has two maximal criteria. In all other cells of \Cref{tab:grid} except one, the frontier has a unique maximal criterion.

\gridmain*

\begin{proof}
Consider first goods instances. Every comparison has $\delta_i^-=\delta_j^+=0$, so by \Cref{lem:additive} its profile is determined by the position of $\Delta_{ij}$ relative to $0\le\delta_j^-\le\delta_i^+\le\delta_i^++\delta_j^-$, and $R_{\vec0}\Rightarrow R_{e_j^-}\Rightarrow R_{e_i^+}\Rightarrow R_{e_i^+e_j^-}$. Thus the profiles of goods comparisons form a chain of five profiles, and EF1 holds exactly when $R_{e_j^-}$ holds, in which case the profile contains $\rhog$ by \Cref{lem:ef1-profiles}. If $F$ accepts $\rhog$, then $\EFone\Rightarrow F$ on goods instances, and EF1 allocations, EF1 and PO allocations, and EF1 and fPO allocations of goods exist \citep{LMMS04,CKMPSW19,BKV18}. If $F$ rejects $\rhog$, then $F$ is not attainable, by \Cref{ex:one-good}, which is a goods instance. Since $\rhog\in\mathcal P(\text{goods})$, $F$ accepts $\rhog$ if and only if $\EFone\Rightarrow F$ on goods instances. This proves the claims for goods.

The argument for chores is symmetric: every comparison has $\delta_i^+=\delta_j^-=0$, EF1 holds exactly when $R_{e_i^-}$ holds, and the profile then contains $\rhoc$. The instance with two agents and one chore shows that $F$ must accept $\rhoc$, and EF1 and fPO allocations of chores exist \citep{MaharaChores}.

For mixed manna without an efficiency requirement, the two single-item instances show that an attainable criterion accepts $\rhog$ and $\rhoc$, so $\EFone\Rightarrow F$ by \Cref{lem:ef1-profiles}. Conversely, EF1 allocations of mixed manna exist \citep{ACIW22}.
\end{proof}

\subsection{Ordinary Pareto optimality}\label{sec:po}

The remaining cell of \Cref{tab:grid} concerns mixed manna with ordinary Pareto optimality. Since every fPO allocation is PO, every criterion implied by IXEF1 or by EF[1,1] is compatible with PO, and by \Cref{thm:grid}, every criterion compatible with PO is implied by EF1. By the discussion following the proof of \Cref{thm:frontier}, a criterion implied by EF1 but by neither IXEF1 nor EF[1,1] implies $\Thp$ or $\Thm$. The frontier for PO is therefore determined by the criteria that lie between EF1 and $\Thp$ or between EF1 and $\Thm$. If $\Thp$ and $\Thm$ are both incompatible with PO, a criterion is compatible with PO exactly when it is compatible with fPO, and EF1, which implies $\Thp$, is then incompatible with PO. If EF1 is compatible with PO, a criterion is compatible with PO exactly when EF1 implies it.

Whether EF1 and PO are compatible for mixed manna is open \citep{LLSW24}; \citet{ACIW22} prove compatibility for two agents, and \citet{GS24} strengthen this to weighted EF1 and fPO. The next theorem proves compatibility in a broad regime, which includes instances on which EF1 is incompatible with fPO.

\nonnegmain*

\begin{proof}[Proof of \Cref{thm:nonneg}]
Among all complete integral allocations that give every agent nonnegative utility, choose $A$ maximizing first the number of agents with positive utility and then the product of their utilities, with the empty product equal to $1$; a maximizer exists because the set of complete allocations is finite and the feasible set is nonempty. We show that $A$ is PO and that for every ordered pair $(i,j)$, either $i$ does not envy $j$, or deleting from $A_j$ one item that $i$ values positively eliminates her envy; in particular, $A$ is EF1. A Pareto improvement of $A$ keeps every utility nonnegative and either increases the number of positive utilities or keeps the same agents positive and increases their product. Thus $A$ is PO.

First take agents $i,j$ with positive utilities, and rescale their valuations so that $v_i(A_i)=v_j(A_j)=1$; on reallocations that keep these two utilities positive, this multiplies the objective by a fixed positive constant. Put $W=v_i(A_j)$ and $a=\max(\{0\}\cup\{v_i(o):o\in A_j\})$, and suppose that $W>1+a$. For an item $o\in A_j$ with $x_o=v_i(o)>0$, put $y_o=v_j(o)$. If $y_o<1$, transferring $o$ to $i$ keeps both utilities positive, so maximality gives $(1+x_o)(1-y_o)\le1$; if $y_o\ge1$, the resulting bound $y_o\ge x_o/(1+x_o)$ holds trivially. In either case $y_o\ge x_o/(1+x_o)\ge x_o/(1+a)>0$. The items of $A_j$ that $i$ values positively have total $i$-value at least $W>1+a$. Collect them until their total $t=v_i(Q)$ first reaches $1$; then $1\le t\le1+a$ and $v_j(Q)\ge t/(1+a)>0$. Leave $Q$ with $j$ and give all of $A_j\setminus Q$, including any items of negative value, to $i$. Agent $i$'s utility becomes $1+W-t>2+a-t\ge1$, so the number of positive utilities is unchanged, and the product of the two utilities exceeds $t(2+a-t)/(1+a)\ge1$, because $t(2+a-t)-(1+a)=(t-1)(1+a-t)\ge0$. This contradicts maximality. Hence $W\le1+a$, which is the claimed deletion when $i$ envies $j$.

If $v_j(A_j)=0$, then $v_i(A_j)\le0$ for every agent $i\ne j$; otherwise transferring all of $A_j$ to $i$ would be a Pareto improvement. Hence no agent, whose utility is nonnegative, envies $j$. Finally, let $v_i(A_i)=0<v_j(A_j)$, and suppose that $i$ envies $j$ and the claimed deletion fails. Then $W=v_i(A_j)>a>0$; choose $g\in A_j$ with $v_i(g)=a$. Pareto optimality implies $v_j(g)>0$, since otherwise transferring $g$ to $i$ would be a Pareto improvement. Leave $g$ with $j$ and transfer every other item of $A_j$ to $i$. Agent $i$ obtains $W-a>0$, agent $j$ keeps $v_j(g)>0$, and all other utilities are unchanged, so the number of positive utilities increases, a contradiction.
\end{proof}

The objective in this proof is the maximum Nash welfare rule of \citet{CKMPSW19}, restricted to allocations that keep every utility nonnegative. The hypothesis is integral feasibility: the proof optimizes over integral allocations and does not use a fractional allocation with nonnegative utilities. In this regime, EF1 can be incompatible with fPO. The instance $\mathcal I^+$ of \Cref{sec:profiles} admits the allocation that gives $g$ and $c$ to agent~$2$, $s$ to agent~$1$, and $t$ to agent~$3$, with utilities $(1,11,1)$. By \Cref{lem:obstructions}, every EF[1,1] and fPO allocation of $\mathcal I^+$ has a comparison whose profile is contained in $\rhop$, which EF1 rejects (\Cref{tab:profiles}). Since EF1 implies EF[1,1], $\mathcal I^+$ admits no EF1 and fPO allocation, whereas \Cref{thm:nonneg} gives an EF1 and PO allocation.

\subsection{Beyond additive valuations}\label{sec:submodular}

The repair predicates of \Cref{eq:repair} and the repair profiles are defined for arbitrary set valuations, so \Cref{def:criteria} applies verbatim. Beyond additivity, however, a profile need not be determined by four corrections as in \Cref{lem:additive}, and the implications among repair predicates used above can fail. For monotone submodular valuations over goods, for instance, EF1 need not imply IEF1: a good may add less to the envious agent's bundle than it contributes to the envied bundle. EF1 and PO can be incompatible already for two agents with monotone submodular valuations over goods \citep{MS26}, and the frontier for PO collapses completely.

\submodularmain*

A valuation $v$ over goods is a \emph{coverage valuation} if there are a finite set of features with nonnegative weights and, for each good $o$, a set of features that $o$ covers, such that $v(S)$ is the total weight of the features covered by the goods of $S$. Coverage valuations are monotone and submodular. Replacing each feature of integer weight $w$ by $w$ features of weight one, covered by the same goods, gives an \emph{unweighted} coverage valuation with the same values. The proof uses an instance with two agents and six goods, extended by two goods of value zero for the balanced statement. The construction adapts the counterexample of \citet{CN26}; the separate features of the goods $p_1,p_2,p_3$ below limit how much a single addition can help even when a deletion from the target is also allowed.

\begin{proof}[Proof of \Cref{thm:submodular}]
Let $P=\{p_1,p_2,p_3\}$ and $M=P\cup\{q,r_1,r_2\}$. For $i\in\{1,2\}$, write $j=3-i$, $H_i=\{q,r_i\}$, and $D_i=P\cup\{r_j\}$. Agent $i$ has a coverage valuation with three kinds of features: for each $p\in P$, a feature of weight $2$ covered only by $p$; a feature of weight $1$ covered only by $r_i$; and, for each $h\in H_i$ and each two-element set $T\subseteq D_i$, a feature of weight $7$ covered by the goods of $\{h\}\cup T$. There are $2\binom42=12$ features of weight $7$, so $v_i(M)=84+6+1=91$.

Agent $i$ covers all features of weight $7$ exactly when her bundle contains $H_i$ or at least three goods of $D_i$. Indeed, both conditions suffice, since every two-element subset of $D_i$ meets any three of its four goods. Conversely, if her bundle misses some $h\in H_i$, it must meet every two-element subset of $D_i$, so it misses at most one good of $D_i$.

For $i\in\{1,2\}$, let $A^i$ be the allocation that gives $H_i$ to agent $i$ and $P\cup\{r_j\}$ to agent $j$. Agent $i$ covers all features of weight $7$ and the feature of $r_i$, so $v_i(A^i_i)=85$. Agent $j$ owns three goods of $D_j=P\cup\{r_i\}$, so $v_j(A^i_j)=84+6+1=91$. We show that $A^1$ and $A^2$ are the only PO allocations. If an allocation $B$ leaves some agent $k$ with an uncovered feature of weight $7$, then $v_k(B_k)\le91-7=84$, while the other agent has utility at most $91$, so $A^k$ Pareto-dominates $B$. At a PO allocation, therefore, both agents cover all features of weight $7$. If neither agent owns her set $H_i$, each owns at least three goods of her set $D_i$; this is impossible, since the two bundles are disjoint and $D_1\cup D_2=P\cup\{r_1,r_2\}$ has five goods. Hence some agent $i$ owns $H_i$. Agent $j$ then lacks $q$, so she owns at least three goods of $D_j=P\cup\{r_i\}$, that is, all of $P$. If agent $i$ also owned $r_j$, moving it to agent $j$ would raise $v_j$ by $1$ without changing $v_i$, since $r_j$ covers only features of weight $7$ for agent $i$, all of which $H_i$ covers. Thus every PO allocation is $A^1$ or $A^2$. Both are PO: a Pareto improvement of $A^i$ gives agent $j$ utility $91=v_j(M)$, which requires all goods of $P\cup\{r_j\}$, and leaves agent $i$ a subset of $H_i$, worth at most $85$.

Fix $i$ and the comparison $(i,j)$ in $A^i$. Agent $i$ values her own bundle at $85$ and the bundle $P\cup\{r_j\}=D_i$ at $84+6=90$. Consider the budget $\vec e=(1,1,1,1)$. Deleting goods from $A^i_i$ and adding goods to $A^i_j$ cannot help, by monotonicity. Adding one good to $A^i_i$ raises its value to at most $85+2=87$, since $H_i$ already covers all features of weight $7$ and a single good covers at most one further feature, of weight at most $2$. Deleting one good from $A^i_j$ leaves three goods of $D_i$, which still cover all features of weight $7$, and loses at most one feature of weight $2$, so the value stays at least $88$. Since $87<88$, the predicate $R_{(1,1,1,1)}$ fails, and by upward closure $\rho_{ij}(A^i)=\varnothing$. Hence a monotone repair criterion compatible with PO on this instance accepts the empty profile, and by monotonicity it accepts every profile. Conversely, the criterion that accepts every profile is compatible with PO, since every finite instance has a PO allocation, and it is likewise compatible with Pareto optimality among balanced allocations. Replacing the weighted features by unweighted ones changes no value.

For the balanced statement, add two goods $z_1,z_2$ that cover no feature, so that a balanced allocation gives each agent four goods. The argument above shows that every allocation of $M$ other than $A^1$ and $A^2$ is Pareto-dominated by $A^1$ or by $A^2$. Both $A^1$ and $A^2$ give two goods of $M$ to one agent and four to the other, so each extends to a balanced allocation by giving $z_1,z_2$ to the agent with two goods. Utilities depend only on the goods of $M$. Hence a balanced allocation whose restriction to $M$ is neither $A^1$ nor $A^2$ is Pareto-dominated by one of these two extensions, so every allocation that is PO among balanced allocations restricts to $A^1$ or $A^2$. The added goods have value zero to both agents, so the comparison above still has the bound $87<88$ under the full budget, and its profile is empty. The original six goods do not suffice for the balanced statement: giving $q,r_1,r_2$ to agent~$1$ and $P$ to agent~$2$ yields an EF1 allocation, with utilities $(85,90)$, that is PO among balanced allocations.
\end{proof}

\section{Computing fair and fractionally efficient allocations}\label{sec:computation}

We now study the computation of the two maximal criteria. For IXEF1, we first turn the proof of \Cref{thm:main} into a reduction to End-of-Line. We then give an algorithm that is strongly polynomial for a fixed number of agents; it also applies to EF[1,1]. For EF[1,1], PPAD membership follows from the work of \citet{CSV26}. All input values are rational and encoded in binary.

\subsection{PPAD membership}\label{sec:ppad}

The computational KKM method of \citet{CSV26} supplies the framework: compute labels together with linear certificates, find a small fully labeled simplex, and recover exact common witnesses by rational linear programming. For IXEF1, the certificates must retain the benefit lists and the potential of \Cref{sec:existence}.

\ppadmembershipmain*

Here PPAD is the class of total search problems that reduce in polynomial time to \emph{End-of-Line}: given a directed graph described by predecessor and successor circuits, in which every vertex has at most one incoming and one outgoing arc, and a known source, find another vertex of total degree one \citep{Papadimitriou94}. Our reduction returns an exact integral allocation.

\paragraph{Exact recovery.}
As \citet{CSV26} do, we use a standard determinant bound for rational linear programs to remove a small error. The coefficients must have bounds that do not depend on that error.

\begin{lemma}[Removing a small error]\label{lem:linear-error}
Consider a family of rational linear programs with objective $\min\tau$ and constraints including $0\le\tau\le1$. Suppose that $d$ bounds the numbers of variables and equations of their standard forms, and $B$ bounds the bit lengths of their integer coefficients, including right-hand sides, after clearing the denominators of each row. Put $\zeta=1/(d!\,2^{Bd})$. If a program in this family has a feasible solution with $\tau<\zeta$, then its optimum is zero. When $d$, $B$, and the encoding length of the program are polynomial in the input length, an exact solution with $\tau=0$ can be computed in polynomial time.
\end{lemma}
\begin{proof}
A feasible program has a finite optimum, since $\tau\ge0$, and its standard form has an optimal basic solution. By Cramer's rule, the denominator of the $\tau$ coordinate of this solution divides an integer basis determinant of absolute value at most $d!\,2^{Bd}$, so a positive optimum is at least $\zeta$. The given feasible solution excludes this. Exact rational linear programming finds an optimal solution of polynomial encoding length.
\end{proof}

We use the computational KKM lemma of \citet{CSV26}: at a query point, a label must come with linear inequalities describing a region on which the same discrete witness remains valid.

\begin{lemma}[{Computational KKM; \citealp{CSV26}}]\label{lem:polyhedral-kkm}
Suppose that a deterministic polynomial-time procedure, given a rational point $w\in\Delta_{n-1}$, returns a label $i\in\supp(w)$, a witness of polynomial length, and a rational polyhedron $Q_w$ over the simplex coordinates and auxiliary variables, such that the projection of $Q_w$ onto the simplex coordinates contains $w$ and is contained in $\Delta_{n-1}$, the returned witness is a witness for label $i$ at every point of this projection, and the numbers of variables and constraints of $Q_w$ and the encoding lengths of its coefficients have polynomial bounds that depend only on the original instance. Then finding a common point $w^*\in\Delta_{n-1}$ together with a witness for every label reduces in polynomial time to End-of-Line.
\end{lemma}

The uniform bound on the coefficients is essential. The coordinates of a query may select a constraint set or a discrete witness. Using them as coefficients in the returned inequalities requires a polynomial bound on their encoding lengths that is independent of the query precision, since otherwise the precision required by \Cref{lem:polyhedral-kkm} could depend on itself.

\paragraph{Computing score maximizers.}
\citet{CSV26} compute their score maximizers with flow networks and certify optimality of a fixed flow by linear primal--dual conditions. We use the same certificate method. The benefit score requires a different network, since benefit lists include chores that an agent does not own; the network of signed prefixes from \Cref{lem:interlace} provides it.

\begin{lemma}[Score maximizers]\label{lem:score-flow}
Given rational positive weights, their prices, and a rational $\mu>0$, an integral maximizer of $\sum_i\lambda_iv_i(A_i)+\mu\Phi(A,p)$ can be computed in polynomial time. Once a maximizing flow and an order of the items by absolute price are fixed, continued optimality is certified by a polynomial-size system of linear inequalities in the weights, the prices, and auxiliary dual variables, whose coefficient lengths have polynomial bounds that do not depend on the query.
\end{lemma}
\begin{proof}
Order the items $o_1,\ldots,o_m$ by decreasing absolute price, and put $a_k=|p_{o_k}|$ and $a_{m+1}=0$. Let $C_k$ and $G_k$ be the numbers of chores and goods among the first $k$ items. For incidences $x_{io}$, the signed prefix is $y_{ik}=\sum_{\ell\le k}\operatorname{sign}(p_{o_\ell})x_{io_\ell}$, and the corresponding benefit count is $C_k+y_{ik}$. With
\[
\phi(h)=\sum_{k'=1}^m\min(k',h)=mh-\frac{h(h-1)}2\qquad(h\in\{0,\ldots,m\}),
\]
threshold integration gives
\begin{equation}\label{eq:score-flow}
\Phi(A,p)=\sum_i\sum_{k=1}^m(a_k-a_{k+1})\,\phi(C_k+y_{ik}).
\end{equation}
Use the network of signed prefixes from the proof of \Cref{lem:interlace}. A good supplies one unit entering an agent chain at its rank, and a chore demands one unit leaving a chain at its rank. The chain arc after position $k$ carries $y_{ik}$, with bounds $-C_k\le y_{ik}\le G_k$, and the final chain arcs meet a terminal with net demand $|\mathcal G|-|\mathcal C|$. Assignment arcs have cost $-\lambda_iv_i(o)$.

Shift the lower bound of each chain arc by $-C_k$, so that its residual flow $C_k+y_{ik}$ lies between $0$ and $k$. Since $\phi(h)-\phi(h-1)=m-h+1$, replace this arc by $k$ parallel unit-capacity arcs with costs $-\mu(a_k-a_{k+1})(m-h+1)$ for $h=1,\ldots,k$. These costs are nondecreasing in $h$, so a minimum-cost flow uses a cheapest initial segment of them, and its cost reproduces the negative of the score term in \Cref{eq:score-flow}. All supplies, bounds, and capacities are integers, and the expanded network has $O(nm^2)$ arcs, so integral minimum-cost flow gives the required allocation in polynomial time \citep{Schrijver03}.

Fix the resulting integral flow. For a fixed order of the items by absolute price, every arc cost is affine in $\lambda$ and $p$, since the signs of the prices are fixed. Dual feasibility, together with equality of the objective of the fixed flow and the dual objective, certifies optimality; the flow is fixed discrete data, so this equality is linear. The capacities and supplies do not depend on the query, and no coordinate evaluated at the query is inserted into the certificate, so all coefficient bounds depend only on the instance, $\mu$, the order, and the flow.
\end{proof}

\paragraph{Proof of PPAD membership.}
We follow the finite-witness method of \citet{CSV26}, using the labels and the potential of \Cref{sec:existence}. We first find common score-maximizing witnesses at a fixed positive $\mu$, and then use a linear program to make support and the minimum-divergence conditions exact while retaining interlacing. The exact witnesses can then be consolidated, even though they need not maximize the perturbed score.

\begin{proof}[Proof of \Cref{thm:ppad}]
Apply \Cref{lem:signs}. The cases $n=1$ and of no remaining item are immediate. For the transformed instance, define $\vmax,\vmin,\kappa,\Gamma,\eta$ and $\lambda=w+\eta\mathbf 1$ as in \Cref{sec:signs}; these quantities have polynomial encoding length, including $\Gamma=\kappa^n$. All prices have fixed nonzero signs, and $0\le\Phi\le\Phimax=nm^2(1+\eta)\vmax$. For distinct $i,j$ and an allocation $A$, let
\begin{equation}\label{eq:residual}
f_{ij}(A)=\Delta_{ij}-\max\bigl\{\delta_i^-,\delta_j^-,\min(\delta_i^+,\delta_j^+)\bigr\}
\end{equation}
be the IXEF1 residual, so that the violation magnitudes of \Cref{eq:violation} are $E_{ij}=\lambda_i(f_{ij}(A))_+$. The corrections $K_{ij}$, the divergences $d_i$, and $u_i,b_i,\sigma_i,\Omega$ are as in \Cref{sec:kkm}. A score maximizer is labeled by an agent minimizing $\sigma_i+d_i$, equivalently by an agent with a minimum label in \Cref{eq:label}.

\emph{A uniform linear program for exact recovery.}
Before choosing $\mu$, consider all tuples of allocations $A^1,\ldots,A^n$, choices of a maximizing agent $k_o$ for every item $o$, orders of the items by absolute price, and branches of the positive parts in $K_{ij}$. Each such discrete choice specifies the following rational linear program in $w$, $p$, and $\tau$:
\begin{equation}\label{eq:exact-witness-lp}
\begin{aligned}
\min\quad&\tau\\
\text{s.t.}\quad&w\in\Delta_{n-1},\quad\lambda_i=w_i+\eta,\quad0\le\tau\le1,\\
&p_o=\lambda_{k_o}v_{k_o}(o),\quad p_o\ge\lambda_jv_j(o)&&(o\in M,\ j\in[n]),\\
&\text{the selected order of absolute prices and branches of }K,\\
&\text{interlacing of the benefit lists of the selected allocations},\\
&0\le p_o-\lambda_iv_i(o)\le\tau&&(o\in A_i^h,\ i,h\in[n]),\\
&d_i(A^i,w)\le d_j(A^i,w)+\tau&&(i,j\in[n]).
\end{aligned}
\end{equation}
All constraints are linear. For interlacing, sort each benefit list by the selected order and pad it with zeros; as in the proof of \Cref{thm:main}, two lists interlace exactly when the $(k+1)$st entry of either is at most the $k$th entry of the other, for $1\le k<m$, and each entry is a fixed signed price or zero. The selected branches make every $d_i$ affine, because each residual $f_{ij}(A^h)$ is a constant determined by the allocation.

These programs have polynomially many variables and constraints, and their coefficients involve only the values, $\vmax$, $\Gamma$, $\eta$, and the discrete choices; in particular, none involves $\mu$. Compute uniform polynomial bounds $d$ and $B$ for their standard forms and the corresponding $\zeta$ of \Cref{lem:linear-error}. We do not enumerate the programs: the bounds follow from the displayed form, the polynomial number of coefficients, and their polynomial encoding lengths. Now fix a positive rational $\mu$ with
\begin{equation}\label{eq:computational-mu}
\mu\Phimax=\tfrac12\min\{\eta\vmin/2,\ \vmax/4,\ \zeta,\ 1\}.
\end{equation}
Its encoding length is polynomial, and the choice precedes the choice of the mesh in \Cref{lem:polyhedral-kkm}, which avoids any dependence of an error bound on its own precision.

\emph{Labels and their cells.}
At a rational query $w$, compute the prices, an order by absolute price, an integral score maximizer by \Cref{lem:score-flow}, and a minimum label, breaking all ties deterministically. The comparison in \Cref{lem:closed} gives $\Omega\le\mu\Phimax$. The proof of \Cref{lem:cover} uses only that a positive residual implies actual envy and that $0\le E_{ij}\le2m\vmax\lambda_i$, so \Cref{lem:domination} and \Cref{eq:computational-mu} again give $d_k\ge\frac34\vmax$ for every agent $k\notin\supp(w)$, while some agent $h\in\supp(w)$ has $\sigma_h+d_h<\vmax/4$. The returned label therefore belongs to $\supp(w)$.

We certify a whole cell on which this allocation and label remain valid. Fix a maximizing agent $k_o$ for every item and retain the price constraints of \Cref{eq:exact-witness-lp}. Fix the order by absolute price. For the computed flow, impose the dual optimality certificate of \Cref{lem:score-flow}. Fix a closed branch for every positive part in $K$, allowing either branch at zero. Finally, impose that the returned label minimizes $\sigma_i+d_i$; the residuals are constants for this allocation, so these inequalities are linear too. This extended rational polyhedron contains the query, certifies the same witness and label throughout its projection, and has polynomial size, with coefficient bounds that depend on the instance and the fixed $\mu$ but not on the query; prices and dual variables remain variables. Thus \Cref{lem:polyhedral-kkm} applies.

\emph{Exact supporting witnesses.}
One End-of-Line computation followed by linear programming gives common rational weights and, for every label $i$, a score-maximizing witness $A^i$. The prices are determined by the common weights, so every decoded cell uses the same prices, and the witnesses interlace by \Cref{lem:interlace}. At this common point, select the maximizing agents, the order, and the branches used in \Cref{eq:exact-witness-lp}. The point is feasible for that program with $\tau=\mu\Phimax$: every slack $p_o-\lambda_iv_i(o)$ of an owned item is at most the welfare loss of its witness, and the minimum-label inequalities give
\[
d_i(A^i,w)-d_j(A^i,w)\le\sigma_j(A^i)-\sigma_i(A^i)\le\Omega(A^i)\le\mu\Phimax.
\]
By \Cref{eq:computational-mu,lem:linear-error}, the program has an exact solution with $\tau=0$. At its weights, all fixed witnesses have positive support, retain interlacing, and satisfy the exact minimum-divergence conditions; score optimality is no longer needed.

\emph{Selecting the output.}
The union of the violation graphs is acyclic by \Cref{lem:potential}, and by \Cref{lem:domination}, every violation of a pair $(i,j)$ satisfies $\lambda_j/\lambda_i\ge1/\kappa$. \Cref{lem:source-selection} finds a witness with $E=0$, which is IXEF1, and its positive support gives fPO for the transformed instance. \Cref{lem:signs} restores the removed items and the original values.

All preprocessing, label evaluations, flow computations, linear programs, and decoding steps take polynomial time, apart from the one End-of-Line call, and the output is an integral allocation of polynomial length. IXEF1 can be verified in polynomial time by \Cref{eq:ixef}. To verify fPO, maximize the sum of utility gains over fractional allocations subject to every agent's utility being at least her utility in the output; this rational linear program has optimum zero exactly at fPO allocations. Thus the allocation search problem belongs to PPAD.
\end{proof}

\subsection{A fixed number of agents}\label{sec:fixed-agents}

The algorithm perturbs the values, enumerates supporting weights, and tests the resulting integral allocations for the chosen criterion. This is the approach of \citet{CSV26} for a fixed number of agents; enumerating the consumption structures that positive weights can support also underlies the algorithms of \citet{BS24} for competitive division of chores. Without bundle-size constraints, a perturbation can make every graph of tied owners a forest, so that few allocations are supported at each weight vector.

\fixedagentsmain*

A lower bound on positive supporting weights lets a sufficiently small perturbation preserve fractional efficiency for the original values. The bound depends only on ratios between nonzero values.

\begin{lemma}[Bounded supporting weights]\label{lem:bounded-support}
Suppose that all nonzero values have magnitudes in $[a,U]$, where $0<a\le U$. If an allocation is supported by positive weights, then it is supported by weights satisfying $\sum_i\lambda_i=1$, $\max_i\lambda_i/\min_i\lambda_i\le(U/a)^{n-1}$, and $\min_i\lambda_i\ge1/(n(U/a)^{n-1})$.
\end{lemma}
\begin{proof}
Consider an item owned by $i$. If $v_i(o)>0$, only positive competing values give nontrivial support constraints, of the form $\lambda_j/\lambda_i\le v_i(o)/v_j(o)$. If $v_i(o)<0$, every competing value must be negative, and support is equivalent to $\lambda_i/\lambda_j\le|v_j(o)|/|v_i(o)|$. If $v_i(o)=0$, every competing value is nonpositive and support imposes no constraint. Thus the logarithms of the weights satisfy feasible difference constraints whose bounds lie in $[-\log(U/a),\log(U/a)]$. Add a source with zero-length arcs to all agents, and use shortest-path distances as logarithmic weights. Feasibility excludes negative cycles, and a shortest simple path uses at most $n-1$ agent arcs, so all distances lie in $[-(n-1)\log(U/a),0]$. Exponentiating and normalizing gives the stated bounds. This only proves existence; the algorithm below solves rational linear equations and computes no logarithms.
\end{proof}

The next lemma combines the Pareto-improvement gap of \citet{CSV26} with a transfer of every monotone repair criterion.

\begin{lemma}[Preserving fairness and efficiency]\label{lem:robust-support}
Let $v$ have integer values of magnitude at most $V\ge1$, and put $D=(n+1)!(mV+1)^{n+1}$. Suppose that $|z_i(o)-v_i(o)|\le\tau$ for all $i,o$, and that an allocation $A$ maximizes $\sum_i\lambda_iz_i(x_i)$ over fractional allocations, for weights with $\sum_i\lambda_i=1$ and $\lambda_i\ge\underline\lambda>0$. If $2m\tau<\underline\lambda/D$, then $A$ is fPO for $v$. If also $(m+4)\tau<1$ and $A$ satisfies a monotone repair criterion $F$ for $z$, then $A$ satisfies $F$ for $v$.
\end{lemma}
\begin{proof}
The first claim is a lemma of \citet{CSV26}, applied to the integral polytope of all fractional allocations. For the second, fix a pair $(i,j)$ and a budget $\vec e$. The two disjoint bundles contain at most $m$ items, so $\Delta_{ij}$ changes by at most $m\tau$, and each of the four corrections changes by at most $\tau$. Hence $\Delta_{ij}-\vec e\cdot\vec\delta$ changes by at most $(m+4)\tau<1$. For $v$ this quantity is an integer, so if it is nonpositive for $z$, it is nonpositive for $v$. By \Cref{lem:additive}, every repair predicate that holds for $z$ holds for $v$, and monotonicity transfers $F$.
\end{proof}

We use the nondegeneracy condition on alternating products of values along cycles, as \citet{BV26} do, and construct an explicit perturbation on a finite rational grid. Zeros remain fixed. Since every retained item has a nonzero maximal weighted value, its tight incidences all involve perturbed nonzero entries.

\begin{lemma}[A perturbation with few supported allocations]\label{lem:forest-perturbation}
Suppose that every item is positive for some agent or strictly negative for every agent. For rational values $v$ and rational $\tau>0$, one can compute rational values $z$, with the same zeros and signs and $|z_i(o)-v_i(o)|<\tau$, such that for every positive weight vector, the bipartite graph joining each item to all its maximizing owners under $z$ is a forest. Consequently, at most $2^{n-1}$ complete allocations are supported at any positive weight vector. The construction uses $n^{O(n)}(m+1)^n\poly(n,m)$ arithmetic operations and comparisons on numbers whose encoding length is polynomial in that of $v$ and $\tau$.
\end{lemma}
\begin{proof}
Decrease $\tau$ if necessary so that it is less than half the magnitude of every nonzero value. Consider the bipartite graph of nonzero agent--item entries and list its simple cycles. A cycle uses at most $n$ agents and $n$ items, so their number $N_{\mathrm{cyc}}$ and the time to list them are at most $n^{O(n)}(m+1)^n$. We make the products of the two alternating sets of entries unequal on every cycle.

Order the nonzero entries. For each entry $o$ in turn, choose its perturbed value from $\{v_o+\tau h/(N_{\mathrm{cyc}}+2):h=1,\ldots,N_{\mathrm{cyc}}+1\}$. At this step, inspect the cycles whose other entries are already fixed. Each such cycle forbids at most one candidate, because its alternating-product equality determines the last entry uniquely, all other factors being nonzero. At most $N_{\mathrm{cyc}}$ candidates are forbidden, so a choice exists, and the inequality for a completed cycle is not affected by later choices. Process each cycle when its last entry is assigned, compute the forbidden candidate indices exactly, sort them, and scan the positive integers for the first index not in the list; this uses comparisons and additions rather than rounding an input-dependent rational. Each cycle is processed once with $O(n)$ rational operations, all products have at most $n$ factors, and all numbers have polynomial encoding length.

At positive weights, every item has a nonzero maximal weighted value by the assumed signs, so every tight incidence is a nonzero entry. A cycle of tight incidences would make its alternating products equal after canceling the weights, a contradiction. The tight graph is therefore a forest with at most $m+n-1$ edges. If $T_o$ is the set of maximizing owners of item $o$, then $\sum_o(|T_o|-1)\le n-1$, and $\prod_o|T_o|\le2^{\sum_o(|T_o|-1)}\le2^{n-1}$. Every supported allocation chooses one owner from each $T_o$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:fixed-agents}]
Clear the denominators of the input by a common positive multiplier, giving integer values of polynomial encoding length. Remove every item that is nonpositive for every agent and zero for some agent, recording such an agent, and keep all other values unchanged. Every remaining item is positive for some agent or strictly negative for every agent. By the restoration step in the proof of \Cref{lem:signs}, which uses no supporting weights, restoring the removed items at their recorded agents preserves every monotone repair criterion. It also preserves fPO: the removed items have nonpositive values, so deleting them from a fractional Pareto improvement of the restored allocation would give a fractional Pareto improvement of the reduced allocation. The cases of one agent and of no remaining item are immediate.

Write $m$ for the remaining number of items and $V=\max(1,\max_{i,o}|v_i(o)|)$, and choose
\[
D=(n+1)!(mV+1)^{n+1},\qquad\underline\lambda=\frac1{n(2V)^{n-1}},\qquad\tau=\min\Bigl\{\frac14,\ \frac1{4(m+4)},\ \frac{\underline\lambda}{8mD}\Bigr\}.
\]
Construct $z$ by \Cref{lem:forest-perturbation}. Its nonzero magnitudes have ratio at most $(V+1/4)/(3/4)\le2V$, so by \Cref{lem:bounded-support}, every positively supported allocation for $z$ is supported by weights in the polytope $P=\{\lambda:\sum_i\lambda_i=1,\ \lambda_i\ge\underline\lambda\}$. By \Cref{lem:robust-support}, every allocation supported at a vector of $P$ is fPO for the original values, and satisfies IXEF1 or EF[1,1] for the original values if it does so for $z$.

Form the hyperplanes
\[
\lambda_i=\underline\lambda\quad(i\in[n]),\qquad\lambda_iz_i(o)=\lambda_jz_j(o)\quad(o\in M,\ i<j).
\]
For each choice of $n-1$ of them, solve their equations together with $\sum_i\lambda_i=1$, and retain unique solutions in $P$. At each retained vector, compute the sets $T_o$ of maximizing owners, enumerate the at most $2^{n-1}$ supported allocations, and return the first one that satisfies the chosen criterion for the original values; it is fPO for those values.

The search succeeds. For IXEF1, \Cref{thm:main} applied to $z$ gives an IXEF1 allocation $A$ for $z$ with positive support; for EF[1,1], the existence theorem of \citet{CSV26} and \Cref{prop:positive-support} give such an allocation. By \Cref{lem:bounded-support}, the polytope of weights in $P$ that support $A$ is nonempty. A vertex of it is determined by the normalization and $n-1$ independent active constraints from the listed hyperplanes, so the enumeration visits it and examines $A$, which passes the test by \Cref{lem:robust-support}. Finally, restore the removed items at their recorded agents.

There are $H\le n+m\binom n2$ hyperplanes and at most $\binom H{n-1}$ systems to solve, each by fraction-free Gaussian elimination, and every candidate is tested by evaluating \Cref{eq:ixef} or the EF[1,1] inequality. Clearing denominators uses at most $nm$ multiplications, and computing $V,D,\underline\lambda,\tau$ uses a number of arithmetic operations polynomial in $n$ and $m$. The perturbation uses the operation bound of \Cref{lem:forest-perturbation}, each linear system uses polynomially many operations in $n$, and each test polynomially many in $n$ and $m$. Together with the $2^{n-1}$ allocations per vector, the number of arithmetic operations is $n^{O(n)}(m+1)^n\poly(n,m)$, which is $(mn)^{O(n)}$ for $n\ge2$ and $m\ge1$. All numbers have encoding length polynomial in $L$: this holds for the scaled values and for $D,\underline\lambda,\tau$; each perturbed entry is a scaled entry plus $\tau h/(N_{\mathrm{cyc}}+2)$ with $h\le N_{\mathrm{cyc}}+1$ and $\log(N_{\mathrm{cyc}}+1)=O(n\log(nm+1))$; each forbidden index is a ratio of products of at most $n$ such entries; and the determinants of the systems and the sums used in the tests have polynomial encoding length. Each arithmetic operation on such numbers takes $\poly(L)$ bit operations, which gives the running time $(mn)^{O(n)}\poly(L)$. For every fixed $n$, the number of arithmetic operations is polynomial in $m$ and does not depend on the magnitudes of the values, so the algorithm is strongly polynomial.
\end{proof}

\subsection{All compatible criteria}\label{sec:consequences}

By \Cref{thm:frontier}, every monotone repair criterion $F$ compatible with fPO is implied by IXEF1 or by EF[1,1], and the preceding results extend to $F$. If $\IXEF\Rightarrow F$, an IXEF1 and fPO allocation satisfies $F$, so \Cref{thm:ppad,thm:fixed-agents} apply. If $\EFmixed\Rightarrow F$, \Cref{thm:fixed-agents} applies, and PPAD membership follows from the padding reduction and the PPAD membership of balanced EF[1,1] with balanced-fPO \citep{CSV26}. In both cases, the output can be verified in polynomial time by \Cref{lem:additive} and linear programming. Since IXEF1 and EF[1,1] coincide with EF1 for goods and for chores (\Cref{lem:pure-domains}), these results also give EF1 and fPO allocations of goods and of chores within the same bounds.

\section{Open questions}\label{sec:open}

The cell of \Cref{tab:grid} for mixed manna and ordinary Pareto optimality is the only one in which the frontier of monotone repair criteria is unknown. By \Cref{sec:po}, it is determined by the criteria that lie between EF1 and $\Thp$ or between EF1 and $\Thm$.

\begin{openquestion}[label={oq:po-frontier}]
For additive mixed manna, which monotone repair criteria $F$ with $\EFone\Rightarrow F\Rightarrow\Thp$ or $\EFone\Rightarrow F\Rightarrow\Thm$ are compatible with PO? In particular:
\begin{enumerate}
\item Is EF1 compatible with PO \citep{LLSW24}? If so, a monotone repair criterion is compatible with PO exactly when EF1 implies it.
\item Is the conjunction of IXEF1 and EF[1,1] compatible with PO? It implies both $\Thp$ and $\Thm$, and it is implied by EF1.
\item Are $\Thp$ and $\Thm$ compatible with PO? If neither is, a monotone repair criterion is compatible with PO exactly when it is compatible with fPO.
\end{enumerate}
\end{openquestion}

\Cref{thm:nonneg} settles the first question when some integral allocation gives every agent nonnegative utility. Its proof requires such an integral allocation, and it is open whether a fractional allocation with nonnegative utilities suffices. The two hypotheses differ: give each of two agents a private good worth $2$ to its owner and $0$ to the other agent, and add one chore worth $-3$ to both. Splitting the chore equally gives both agents positive utility, while every integral allocation leaves the owner of the chore with negative utility; this instance still admits an EF1 and PO allocation. A counterexample to fractional efficiency alone cannot settle the first question.

For divisible chores, computing a competitive equilibrium with equal incomes is CLS-complete, whereas an envy-free and PO division can be computed in strongly polynomial time \citep{Divisible26}. For indivisible mixed manna, both search problems below are PPAD-complete \citep{ChoresPPAD26}. For a fixed number of agents, \Cref{thm:fixed-agents} gives algorithms that run in $(mn)^{O(n)}\poly(L)$ time. Can we avoid that the exponent of $m$ depends on $n$?

\begin{openquestion}[label={oq:complexity}]
For additive mixed manna, is computing a complete IXEF1 and fPO allocation fixed-parameter tractable in the number of agents, that is, solvable in $f(n)\poly(m,L)$ time for some computable function $f$? What about a complete EF[1,1] and fPO allocation?
\end{openquestion}

For chores, computing an EF1 and fPO allocation is PPAD-hard even when each agent has at most three distinct costs, all positive integers bounded by a polynomial in $n$ \citep{ChoresPPAD26}. Hence, there is no pseudopolynomial-time algorithm unless every problem in PPAD can be solved in polynomial time. In this reduction, the sets of three costs differ across agents, which leaves open the case of a common set of costs. When all costs lie in a common set of two values, EF1 and fPO allocations of chores can be computed in polynomial time \citep{GMQ22}; independently, \citet{EPS22} give a polynomial-time EF1 and PO algorithm for bivalued chores, for which PO and fPO coincide. Three common costs are the first case beyond these results.

\begin{openquestion}[label={oq:common-alphabet-chores}]
For every fixed integer $k$, can an EF1 and fPO allocation of chores be computed in time polynomial in $n$, $m$, and $L$ when all costs belong to one common set of at most $k$ positive rationals?
\end{openquestion}

By \Cref{thm:frontier}, effective common bounds on bundle sizes leave EF[1,1] as the unique maximal criterion. Under category constraints, the items are partitioned into categories, and each category has its own common bounds on the number of its items in every bundle. If some category has bounds that exclude an allocation of its items, the construction of \Cref{lem:bound-obstructions}, placed in that category with every other item worth zero to every agent, shows that a criterion compatible with fPO among the allocations obeying all bounds must be implied by EF[1,1]; in particular, IXEF1 is not compatible. For two agents, EF[1,1] is compatible with fPO under category constraints. Indeed, \citet{Shoshan23} give an EF[1,1] allocation that obeys common category upper bounds and maximizes a weighted welfare with positive weights among such allocations. The fractional allocations obeying the category bounds form an integral polytope, since its constraints are those of one bipartite assignment problem per category with integral bounds, so this allocation also maximizes the weighted welfare among them and is therefore fPO among them. For two agents, a common lower bound $\ell$ in a category of $m_c$ items is equivalent to the common upper bound $m_c-\ell$, so lower bounds are covered as well.

\begin{openquestion}[label={oq:bounds}]
For three or more agents under category constraints, is EF[1,1] compatible with fPO among the allocations that obey all category bounds? Which monotone repair criteria are compatible when several categories have bounds that exclude some allocation of their items?
\end{openquestion}

Beyond additive valuations, \Cref{thm:submodular} shows that the frontier for PO is trivial already for two agents with coverage valuations over goods, with or without balancedness. Finally, the repair framework extends naturally to larger budgets, which permit adding or deleting several items in each bundle.

\begin{openquestion}[label={oq:larger-budgets}]
For an integer $k\ge2$, define repair predicates for budgets $\vec e\in\{0,\ldots,k\}^4$ and monotone repair criteria as in \Cref{def:criteria}. Which of these criteria are compatible with fPO for additive mixed manna, and does the frontier still have exactly two maximal criteria?
\end{openquestion}

\bibliography{ixef1-revised}

\clearpage
\appendix
\section{Two flaws in the chore algorithms of Garg, Murhekar, and Qin}\label{app:garg-audit}

We distinguish a gap in a termination argument from a counterexample to an algorithm's output guarantee. The former concerns the three-agent EF1 and fPO algorithm of \citet{GMQ23}; the latter concerns their separate algorithm for EFX and fPO with bivalued costs. Algorithm and line numbers below refer to the full version, arXiv:2212.02440v2. Neither example disproves an existence theorem. In particular, \citet{GMQ24} independently establish polynomial-time weighted EF1 and fPO for three valuation types, covering three agents as a special case.

Throughout this appendix costs are positive, $c_i=-v_i$, and $p_g>0$ denotes a chore's payment. For a bundle $S$, put $P(S)=\sum_{g\in S}p_g$ and $Q(S)=P(S)-\max_{g\in S}p_g$, with $Q(\varnothing)=0$. An agent's minimum pain per buck is $\alpha_i=\min_g c_i(g)/p_g$; a chore is MPB for that agent when it attains this minimum. Payment EF1, abbreviated pEF1, requires $Q(A_i)\le P(A_j)$ for every $i,j$. The algorithm's big earner maximizes $Q(A_i)$, its least earner minimizes $P(A_i)$, and its remaining agent is the middle earner. At a competitive equilibrium every owned chore is MPB for its owner. A pEF1 competitive equilibrium is EF1 and fPO.

\subsection{A reachable failure of the printed termination argument}

The termination proof for three agents asserts that, after a transfer between the middle and least earners changes the identity of the least earner, the next transfer cannot again be between these two agents. It argues from the new middle earner's lack of pEF1-envy toward the new least earner. That implication depends on which shared MPB chore is selected: the absence of pEF1-envy supplies some deletion, while line~11 permits selecting a different shared chore.

\begin{example}[The next transfer can return to the same pair]\label{ex:garg-termination}
There are three agents $a,1,2$ and nine chores indexed $0,\ldots,8$, with costs
\[
\begin{array}{c|rrrrrrrrr}
 &0&1&2&3&4&5&6&7&8\\\hline
c_a&1&5&1&10&12&8&2&8&1\\
c_1&1&3&1&7&7&5&1&5&1\\
c_2&1&3&1&6&7&5&1&5&1
\end{array}
\]
Initialize Algorithm~1 with all chores at $a$ and $p=c_a$. Select the least-index eligible chore whenever the pseudocode permits a choice. Break initial role ties by the order $a,1,2$. The following sequence is legal:
\begin{enumerate}
\item transfer chore $6$ from $a$ to agent $1$;
\item decrease payments on the two non-big-earner bundles by $6/7$;
\item transfer chore $4$ from $a$ to agent $2$;
\item decrease payments on the two non-big-earner bundles by $35/36$;
\item transfer chore $1$ from $a$ to agent $1$;
\item transfer chore $3$ from $a$ to agent $2$.
\end{enumerate}
The resulting state is
\[
A_a=\{0,2,5,7,8\},\quad A_1=\{1,6\},\quad A_2=\{3,4\},\qquad
p=(1,5,1,10,35/3,8,5/3,8,1).
\]
Agent $a$ is the big earner, agent $2$ the middle earner, and agent $1$ the least earner. The only chore of agent $2$ that is MPB for agent $1$ is chore $4$. Deleting it leaves payment $10>20/3=P(A_1)$, so the test at line~12 succeeds, and lines~13--14 transfer it to agent $1$. Agent $2$, whose payment is now $10$, becomes the least earner; agent $1$, whose payment is $55/3$, becomes the middle earner. The latter does not pEF1-envy agent $2$, since deleting chore $4$ leaves $20/3\le10$.

Nevertheless the next selected shared MPB chore is chore $1$, of payment $5$. Deleting that chore from agent $1$ leaves $40/3>10$, so the test at line~12 succeeds again, and lines~13--14 transfer it to agent $2$. The loop has not already terminated: immediately before this second transfer, agent $a$ has own cost after its best deletion equal to $11$, while its cost for agent $2$'s singleton is $10$. Thus the next transfer after the role change is again between the same pair, contrary to the printed assertion.
\end{example}

The execution subsequently reaches EF1; it is not a nontermination example. Selecting a maximum-payment shared MPB chore at lines~8 and~11 prevents this particular inference error: after a transfer from the middle earner to the least earner reverses their roles, the transferred chore is a shared witness whose deletion establishes pEF1-nonenvy, and deleting a maximum-payment shared chore can only help. The unspecified-choice proof as printed still cannot use that argument, and a full termination proof for the modified pseudocode would require checking the remaining cases. Our algorithm for a fixed number of agents does not rely on it, and we make no priority claim for the three-agent case.

\subsection{The displayed bivalued EFX algorithm can fail EF1}

For chores, EFX requires $c_i(A_i-g)\le c_i(A_j)$ for every owned chore $g$ and every target $j$; with positive costs it suffices to check deletion of a cheapest own chore. The following example violates even the weaker EF1 condition at the output of the displayed algorithm.

\begin{example}[Ten bivalued chores]\label{ex:garg-efx-failure}
There are three agents $a,b,c$ and ten chores. The costs are in $\{2,5\}$:
\[
\begin{array}{c|c|ccc}
\text{Chore(s)}&\text{Multiplicity}&c_a&c_b&c_c\\\hline
u_1&1&2&5&2\\
u_2&1&2&2&2\\
v_1,v_2,v_3&3&2&2&2\\
w_1&1&5&2&2\\
w_2,w_3&2&2&2&2\\
z_1,z_2&2&5&5&5
\end{array}
\]
Divide all costs and payments by $2$ to put the instance in the paper's normalization $\{1,k\}$ with $k=5/2$. Write $K=\{z_1,z_2\}$ for the universally expensive chores. All other chores are cheap for at least one agent.

The initialization procedure can assign the eight non-$K$ chores as $\{u_1,u_2\}$ to $a$, $\{v_1,v_2,v_3\}$ to $b$, and $\{w_1,w_2,w_3\}$ to $c$, with normalized payments $1$. Every owner pays cost $1$ per owned chore, and the counts are $(2,3,3)$. Selecting $b$ as big earner requires no transfer: its earning after deleting one chore is $2$, equal to the minimum total earning. Because $b$ owns universal cheap chores, its component includes all agents, so the initialization returns a single group. Algorithm~4 then gives $z_1$ to the uniquely smallest bundle $a$. All total counts become $3$, and choosing $b$ for $z_2$ is a legal tie break among agents with no $K$ chore. Thus Algorithms~7 and~8 can receive
\[
A_a=\{u_1,u_2,z_1\},\qquad
A_b=\{v_1,v_2,v_3,z_2\},\qquad
A_c=\{w_1,w_2,w_3\}.
\]
In the original cost scale, the own costs are $(9,11,6)$. This allocation is cost-minimizing, fully balanced in the paper's sense, EF1, and fPO. Its unique EFX-envy is $b\to c$: $11-2=9>6$. Agent $a$ does not EFX-envy $c$, since $9-2=7\le9=c_a(A_c)$.

In Algorithm~7, choose $(i_1,i_2,i_3)=(c,a,b)$. The test at line~6 fails because $w_1$ is not MPB for $a$, and the test at line~13 fails because $u_1$ is not MPB for $b$. Hence it invokes Algorithm~8 without changing this allocation. Algorithm~8 selects exactly the displayed roles $a,b,c$, and may choose $j_c=w_1$.

The successive branches before line~19 all fail. Agent $b$ has no chore that is non-MPB for $c$; $k>2$; agent $a$ has two cheap chores; and no chore of $a$ is MPB for $b$ but not $c$. The line~19 condition holds for $j_a=u_1$, which is MPB for $c$ but not $b$. Line~20 transfers $u_1$ from $a$ to $c$. Now $b$ EFX-envies $a$, because $11-2=9>7=c_b(\{u_2,z_1\})$. Line~23 therefore transfers one cheap chore of $b$, say $v_1$, to $c$.

The returned allocation is
\[
A'_a=\{u_2,z_1\},\qquad
A'_b=\{v_2,v_3,z_2\},\qquad
A'_c=\{w_1,w_2,w_3,u_1,v_1\}.
\]
Agent $c$ owns five chores of cost $2$, so deleting any one leaves cost $8$. Its cost for $A'_a$ is $7$. Thus the output is not EF1 and hence not EFX.
\end{example}

This example refutes the displayed algorithm's claimed output guarantee. It does not refute the existence of EFX and fPO on this instance: the alternative allocation
\[
\{u_1,u_2,z_1\},\qquad \{v_2,v_3,z_2\},\qquad
\{w_1,w_2,w_3,v_1\}
\]
has own costs $(9,9,8)$ and costs after deleting a cheapest own chore $(7,7,6)$. Agent $a$ evaluates the other bundles at $9$ and $11$; agent $b$ at $12$ and $8$; and agent $c$ at $9$ and $9$. Hence it is EFX. Every non-$K$ chore goes to a cost-$2$ agent, so it is also cost-minimizing and fPO. The correction of the termination argument for Algorithm~1 and the correction of the separate EFX procedure are different issues.

\end{document}